\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Kefeng Liu and Hao Xu},
  pdftitle={Yau's finiteness question for simply connected manifolds with positive sectional curvature},
  bookmarksnumbered=true,bookmarksdepth=2}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Yau's finiteness question for simply connected manifolds\\ with positive sectional curvature}
\author{Kefeng Liu \and Hao Xu}
\date{}

\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
We construct metrics of strictly positive sectional curvature on a family of
circle bundles over $\mathbb{CP}^2\times\mathbb{CP}^2$.
These closed simply connected nine-manifolds are pairwise nonhomeomorphic.
We exhibit three infinite subfamilies of fixed homotopy type, including
one of the homotopy type of $\mathbb{CP}^2\times S^5$.
To the best of our knowledge, this gives the first negative answer to
Yau's finiteness question in the simply connected case.
\end{abstract}

\vspace*{-0.65\baselineskip}
\begingroup
\linespread{0.76}\selectfont
\tableofcontents
\endgroup
\vspace*{-0.55\baselineskip}

\section{Statement and topology}\label{sec:1}

Yau's Problem~11 in \cite{Yau} asks whether, for a given closed positively curved
manifold, only finitely many diffeomorphism types of closed positively curved
manifolds are homotopy equivalent to it. We study this question in the simply
connected case. 

Write $L_1,L_2$ for the two tautological lines on $B=\mathbb{CP}^2\times\mathbb{CP}^2$ and $x,y$ for
their first Chern classes. Denote the unit circle bundle of $L_1^a\otimes L_2^b$ by $X_{a,b}$. It
has dimension nine. In expressions for points, powers of unit vectors denote tensor powers.

The diagonal projective deformation and the two families of commuting moments
come from our construction of positively curved metrics on $B$ in Liu and Xu~\cite{LiuXu}.
Li and Petersen~\cite[Theorem~1.1]{LiPetersen} obtained positive sectional
curvature on $B$ by deforming the Fubini--Study product.
On $X_{a,b}$ one must also control planes containing a vertical direction
and planes close to them.

\newpage
\begin{theorem}\label{main}
For every integer $\ell\ge 2$ for which $\gcd(\ell+3,15)=1$, put
\[
a=\ell+3,\qquad b=4\ell-3,\qquad m=a+b=5\ell .
\]
Then $X_{a,b}$ is a closed simply connected nine-manifold admitting
a smooth metric of strictly positive sectional curvature.
The manifolds $X_{a,b}$ for distinct admissible values of $\ell$ are
pairwise nonhomeomorphic and hence pairwise nondiffeomorphic.

As $j$ ranges over the nonnegative integers, each row of the following
table gives an infinite subfamily of the indicated homotopy type.
\[
\begin{array}{ccc}
 \toprule
 \ell & (a,b) & \text{\normalfont Homotopy type of }X_{a,b}\\
 \midrule
 60j+5  & (60j+8,\,240j+17)  & \mathbb{CP}^2\times S^5\\
 60j+4  & (60j+7,\,240j+13)  & X_{1,1}\\
 60j+11 & (60j+14,\,240j+41) & X_{1,2}\\
 \bottomrule
\end{array}
\]
\end{theorem}

Ottenburger~\cite[Corollary~1.2]{Ottenburger} gave a negative answer to Yau's
finiteness question in dimension five. His examples have fundamental group
$\mathbb Z/r\mathbb Z$ with $r>1$. Theorem~\ref{main} shows that finiteness
also fails for simply connected nine-manifolds.

The first Pontryagin class distinguishes the homeomorphism types.
For a generator
$u\in H^2(X_{a,b};\mathbb Z)$, the square $u^2$ generates $H^4(X_{a,b};\mathbb Z)$ and
\[
 p_1(TX_{a,b})=3(a^2+b^2)u^2.
\]
The two possible choices of $u$ give the same square.

\subsection{Topology of the bundles}\label{top-bundles}
We first prove the topological assertions independently of the metric.
Throughout this subsection cohomology has integer coefficients unless
indicated otherwise. Since $b=4a-15$, the hypothesis gives
$\gcd(a,b)=1$. The homomorphism
$(z_1,z_2)\mapsto z_1^a z_2^b$ from the two-torus to the circle is onto
with connected kernel $\{(z^b,z^{-a}):|z|=1\}$. Indeed the primitive row
$(a,b)$ is the first row of a unimodular integer matrix. Thus the map
$(p,q)\mapsto p^a q^b$ on unit representatives induces a diffeomorphism
\[
 X=X_{a,b}\simeq(S^5\times S^5)/\{(z^b,z^{-a}):|z|=1\}.
\]
This follows also by using local trivializations of the two Hopf bundles.
In particular $X$ is closed, connected and orientable. The exact homotopy
sequence of this free circle action gives
\[
 \pi_1X=0,\qquad \pi_2X\simeq\mathbb Z,\qquad
 \pi_iX\simeq\pi_i(S^5\times S^5)\quad(i\ge3).
\]

\noindent\textbf{Cohomology and the smooth invariant.}
For the bundle $\pi:X\to B$ the Euler class is $e=ax+by$ with the
complex orientation. In every positive even degree the Gysin sequence
identifies $H^{2j}(X)$ with $H^{2j}(B)/eH^{2j-2}(B)$ via $\pi^*$, since
$H^{2j-1}(B)=0$. In the ring
$\mathbb Z[x,y]/(x^3,y^3)$ the truncation relations do not affect
degrees two and four. Choose integers $c_1,c_2$ with $bc_1-ac_2=1$.
Then $e,c_1x+c_2y$ form an integral basis in degree two. Consequently,
for $u=\pi^*(c_1x+c_2y)$,
\[
 \pi^*x=bu,\quad \pi^*y=-au,\qquad
 H^2(X)=\mathbb Zu,\quad H^4(X)=\mathbb Zu^2 .
\]
In degree six multiplication by $e$ on the ordered bases
$(x^2,xy,y^2)$ and $(x^2y,xy^2)$ has matrix
$\left(\begin{smallmatrix} b&a&0\\0&b&a\end{smallmatrix}\right)$.
The greatest common divisor of its maximal minors is one. Hence its
cokernel is zero and $H^6(X)=0$.

The vertical tangent line is trivial, so a connection gives
$TX\simeq\pi^*TB\oplus\mathbb R$. On each projective factor the complex
Euler sequence identifies the tangent bundle plus a trivial complex
line with three copies of the dual tautological line. A complex line
with first Chern class $v$ has first real Pontryagin class $v^2$.
Additivity in degree four now gives
\[
 p_1(TX)=3\pi^*(x^2+y^2)=3(a^2+b^2)u^2 .
\]
A diffeomorphism must send a degree-two generator to a generator and
therefore preserves its square. Both $a$ and $b$ are positive and
strictly increasing with $\ell$, so different parameters give
nondiffeomorphic manifolds.

\noindent\textbf{Finiteness of the homotopy types.}
Write $P_jX$ for the $j$th Postnikov section. The map $X\to P_jX$
induces an isomorphism on $\pi_i$ for $i\le j$, and the target has no
higher homotopy groups. We use the ordinary simply connected Postnikov
construction, in which the extension by $\pi_jX$ is the homotopy fiber
of a map $P_{j-1}X\to K(\pi_jX,j+1)$.
Here $P_4X=K(\mathbb Z,2)$ up to homotopy, and $\pi_5X=\mathbb Z^2$.
Thus the next fibration is
\[
 K(\mathbb Z^2,5)\longrightarrow P_5X\longrightarrow K(\mathbb Z,2),
 \qquad
 k_5\in H^6(K(\mathbb Z,2);\mathbb Z^2)\simeq\mathbb Z^2 .
\]
We show that $k_5$ is primitive. The homotopy fiber of $X\to P_5X$
is $5$-connected, so its reduced cohomology vanishes through degree five.
In the cohomology spectral sequence no differential can then hit the
entry $(6,0)$, giving an injection $H^6(P_5X)\hookrightarrow H^6(X)=0$.
In the spectral sequence of the displayed fibration the only possible
differential into $(6,0)$ is
\[
 d_6:H^5(K(\mathbb Z^2,5))\longrightarrow H^6(K(\mathbb Z,2)).
\]
It must be surjective. By naturality from the path fibration of
$K(\mathbb Z^2,6)$, this transgression evaluates a homomorphism
$\mathbb Z^2\to\mathbb Z$ on $k_5$, up to an overall sign. Hence its two
coordinates are relatively prime. Changing the basis of $\mathbb Z^2$
takes every such vector to $(1,0)$, so only one fifth stage occurs.

For $6\le j\le9$ the groups $\pi_jX$ are fixed finite groups by
Serre's finiteness theorem for odd spheres~\cite{Serre}. The preceding
stage has finitely generated integral homology in each degree. This
holds initially for $K(\mathbb Z,2)$ and follows at each extension
from the homology spectral sequence and the finite type of
$K(G,i)$ for a finitely generated abelian group $G$. Thus
$H^{j+1}(P_{j-1}X;\pi_jX)$ is finite by the universal coefficient
theorem. Induction gives only finitely many possible ninth stages.

For clarity, let $X,X'$ be two of the manifolds with a homotopy
equivalence $P_9X\to P_9X'$. Compose it with $X\to P_9X$.
After replacing $X'\to P_9X'$ by a fibration, the composite lifts
up to homotopy to $f:X\to X'$. Indeed the fiber is $9$-connected and
$X$ has a CW structure of dimension nine, so the obstructions to
extending the lift across its cells all vanish. The induced map on
$\pi_i$ is an isomorphism for $i\le9$. Relative Hurewicz applied to
the mapping cylinder pair gives isomorphisms on homology below degree
nine and a surjection in degree nine. The latter is an isomorphism
because both top homology groups are $\mathbb Z$. All higher homology
vanishes, so the homological Whitehead theorem for simply connected
CW complexes makes $f$ a homotopy equivalence.

Thus the existence of an infinite subfamily of one homotopy type
already follows without a classification theorem, since there
are infinitely many admissible values of $\ell$. To identify the
three subfamilies in Theorem~\ref{main}, we use the precise
classification below.

\medskip
\noindent\textbf{Explicit homotopy types.}
By Shen and Su~\cite[Theorem~1.8(i)]{ShenSu}, two quotients of
$S^5\times S^5$ by free diagonal linear circle actions are homotopy
equivalent if and only if the sums of the six squared weights are
congruent modulo $24$.
Here the weights are $(b,b,b)$ and $(-a,-a,-a)$. Thus the sum
is $3Q$, where
\[
 Q=a^2+b^2=17\ell^2-18\ell+18\equiv(\ell-1)^2+1\pmod 8 .
\]
Thus two of our bundles are homotopy equivalent if and only if
their values of $Q$ agree modulo eight. Squares modulo eight are
$0,1,4$, so the only possible residues of $Q$ are $1,2,5$.

For $\ell=60j+5,60j+4,60j+11$, respectively, the residues of $\ell+3$
modulo $15$ are $8,7,14$, all relatively prime to $15$. Substitution
in $a=\ell+3$ and $b=4\ell-3$ gives the pairs in Theorem~\ref{main}.
Since $60$ is divisible by four, the residues of $(\ell-1)^2$ modulo
eight are respectively $0,1,4$. Thus the three rows have $Q$
congruent to $1,2,5$, respectively. The quotient with weight lists
$(1,1,1)$ and $(0,0,0)$ is $\mathbb{CP}^2\times S^5$ and has sum
of squared weights $3$. For $X_{1,1}$ and $X_{1,2}$ the corresponding
sums are $6$ and $15$. This proves all three homotopy identifications.
The curvature assertion concerns the bundles in the middle column.
A homotopy equivalence alone does not transfer a metric to the
representative in the last column.

\noindent\textbf{Distinguishing homeomorphism types.}
A homeomorphism would preserve the square of the integral
degree-two generator. By Novikov's topological invariance of
rational Pontryagin classes, it would have to preserve
$3Q u^2$ in rational cohomology. This is impossible since $u^2$
has infinite order and $Q$ is strictly increasing for $\ell\ge2$.
This distinguishes every pair of distinct admissible parameters,
including those in different rows of Theorem~\ref{main}.

\subsection{Outline of the metric argument}
We start with a nonnegatively curved metric on the tensor circle
bundle and deform it by a diagonal unitary action. Its zero planes
correspond to pairs of commuting moment matrices. Their kernels
either coincide or are distinct. Section~\ref{sec:2} identifies
the two families and proves a positive lower bound for the
transverse Hessian of the curvature numerator. Section~\ref{sec:3}
computes the variations and the change in the minimum over nearby
points and planes.

For distinct kernels, varying the group metric produces a cubic
term. We combine it with a horizontal perturbation of order
$\epsilon^{3/2}$ depending on the fiber phase. Sections~\ref{sec:4}
and~\ref{sec:5} construct its angular entries and cancel the lower
orders. The averaging lemma of Section~\ref{sec:6} converts a
positive phase average into a pointwise inequality. These changes
preserve the flat planes with common kernel. To treat those planes,
Section~\ref{sec:7} uses the motion of the eigenlines and constructs
tensors smooth also at coincident and orthogonal projective lines.
Their leading amplitude is of order $\epsilon^2$.
In both cases the small fiber length amplifies the useful term in
the second variation. Section~\ref{sec:8} chooses the parameters
so that the two minimized numerators are positive, with leading
orders $\epsilon^3$ and $\epsilon^4$, respectively.
We complete the proof of Theorem~\ref{main} in Section~\ref{sec:8.2}
by proving strict positivity of the sectional curvature on every two-plane.

The actual perturbations depend on the circle variable, and
the estimates are made separately for each bundle. Uniform
geometric bounds enter the quantitative question of Kapovitch,
Petrunin and Tuschmann~\cite[Question~1.1]{KPT} and the injectivity
radius question of Klingenberg and Sakai~\cite{KS86}. Ge, Jiang, Qian and
Tuschmann~\cite{GJQT} and
Alattar, Corro and Harvey~\cite{ACH} answered the latter question in the negative
on $S^2\times S^3$.

\medskip
\noindent\textbf{Disclosure of AI assistance.}
GPT was used as an assistive tool for literature search
and proof development.
The authors take full responsibility for all content of this paper.

\section{The reference metric and its zero planes}\label{sec:2}

\subsection{The quotient and the source vectors}
Let $g_B$ be the product of the two Fubini--Study metrics of holomorphic
sectional curvature four. We identify $T_{[p]}\mathbb{CP}^2$ with
$p^\perp\subset\mathbb C^3$ for a unit vector $p$, with real scalar
product $\operatorname{Re}(x^*y)$. Changing $p$ by a phase changes its
tangent representative by the same phase. Write
$\langle A,B\rangle=-\operatorname{tr}(AB)/2$ on $\mathfrak u(3)$.
For $x\perp_{\mathbb C}p$ the moment map on tangent vectors and the
infinitesimal action are
\[
\mu_p x=xp^*-px^*,\qquad \rho_p A=(I-pp^*)Ap .
\]
Indeed $-\operatorname{tr}((xp^*-px^*)A)/2=\operatorname{Re}(x^*Ap)$
and $-\operatorname{tr}((xp^*-px^*)^2)/2=|x|^2$. Thus the maps are
adjoint and $\mu_p$ is isometric. All analogous formulas hold at $q$.

On $S^5\times S^5$ let $\alpha_p=-i p^*dp$, $\alpha_q=-i q^*dq$.
The form $a\alpha_p+b\alpha_q$ is invariant under the kernel circle
of Section~\ref{top-bundles} and kills its generator. It descends to
the tensor product connection $\theta$ with $\theta(\partial_\phi)=1$,
where $\partial_\phi$ generates multiplication of the tensor by $e^{i\phi}$.
Define
\[
g_\tau=\pi^*g_B+\tau\theta^2,\qquad 0<\tau(a^2+b^2)<1.
\]
This is a quotient of two Berger five-spheres with horizontal metric as above and Hopf metric
multiplied by $d=\tau(a^2+b^2)$. Indeed the minimum of $d(v_1^2+v_2^2)$ subject to $av_1+bv_2=t$ is
$\tau t^2$. For a single Berger sphere use the quotient map
$(p,\lambda)\mapsto\lambda p$ from $S^5_{\rm rd}\times S^1$
with circle coefficient $d/(1-d)$. Its fibers are the orbits of
$(p,\lambda)\mapsto(e^{is}p,e^{-is}\lambda)$. In the combined
lift a tangent vector with projective components $x,y$ and vertical
momentum $z=\tau t$ has round sphere components
\[
x+iazp,\qquad y+ibzq.
\]
Indeed the minimizing Hopf speeds are $v_1=at/(a^2+b^2)$
and $v_2=bt/(a^2+b^2)$. In the preceding round-sphere quotient,
a Hopf speed $v$ splits into $dv$ on the sphere and $(1-d)v$
on the auxiliary circle, by minimizing
$r^2+d(v-r)^2/(1-d)$ in $r$. Thus $dv_1=az$ and $dv_2=bz$. In particular the Berger spheres have positive
sectional curvature by the injectivity of the projection of their horizontal lift to the round
tangent space and O'Neill's formula~\cite{ONeill}.

Let $\rho$ be the infinitesimal diagonal left action of $\mathrm U(3)$ on $X$, and let $\mu$ be its
adjoint for $g_\tau$. On the above vector it is
\[
\mu_p x+\mu_q y+2iz(app^*+bqq^*).
\]
Here and below the notation $(x,y,z)$ for a source vector uses
\emph{momentum} $z=\tau\theta(U)$ in the last slot. The vertical part
of the moment follows by pairing $2iz(app^*+bqq^*)$ with an arbitrary
$A$ and using $\theta(\rho A)=-i(ap^*Ap+bq^*Aq)$.
For any positive definite self-adjoint $E$ on $\mathfrak u(3)$ set
\begin{equation}\label{eq:2.1}
C_E=I+\rho E\mu,\qquad
        g_{\tau,E}(C_E U,V)=g_\tau(U,V).
\end{equation}
We call $U$ the source vector of $C_EU$. The operator $C_E$ is
positive and self-adjoint for $g_\tau$, since
$g_\tau(C_EU,U)=g_\tau(U,U)+\langle E\mu U,\mu U\rangle$.
We describe its geometric meaning. Put the left-invariant metric with
value $\langle E^{-1}\cdot,\cdot\rangle$ at the identity on $\mathrm U(3)$.
The quotient map on $X\times\mathrm U(3)$ is $\Psi(v,O)=O^{-1}v$
for the diagonal left action. At $(v,I)$ the vertical vectors are
$(\rho A,A)$, and
\[
 (U,-E\mu U)\perp(\rho A,A),\qquad
 d\Psi_{(v,I)}(U,-E\mu U)=U+\rho E\mu U=C_EU .
\]
The scalar product of two such
horizontal lifts is
\[
 g_{\tau,E}(C_EU,C_EV)
 =g_\tau(U,V)+\langle\mu U,E\mu V\rangle=g_\tau(U,C_EV).
\]
This proves \eqref{eq:2.1} for the quotient metric. One may first lift
$U$ to the product of the Berger spheres, since the unitary action
commutes with the kernel circle. On that product times the group,
the two vertical actions together have injective infinitesimal action
because the group component first forces the unitary generator to be
zero and the kernel circle acts freely.

Write $C_E^B$ for the same change on $B$. For a horizontal vector of $g_\tau$, its image under $C_E$
is horizontal for $g_{\tau,E}$ and projects to the image under $C_E^B$ of its projection. Indeed its
pairing with any vertical vector vanishes by \eqref{eq:2.1}, and its length is given by the
corresponding base metric. If $H_0$ is the $\theta$-horizontal lift, the new lift of a base
vector $v$ is $C_E H_0((C_E^B)^{-1}v)$. This is independent of $\tau$,
since the moment of $H_0$ has no vertical term. It commutes with the
fiber circle when applied to a field on $B$. A \emph{horizontal variation} in the following
argument is a smooth symmetric form $\mathcal H$ on the pulled-back bundle $\pi^*TB$, allowed to
depend on the point of $X$. It denotes the additive tensor
\begin{equation}\label{eq:2.2}
H_E(V,W)=\mathcal H((C_E^B)^{-1}d\pi V,(C_E^B)^{-1}d\pi W).
\end{equation}
This convention keeps its entries fixed on images of prescribed horizontal source columns.

For $E=TI$ with $T>0$ the background is nonnegatively curved. A flag is a point and a real source
two-plane. We use the numerator $N_g(X_1,X_2)=g(R(X_1,X_2)X_2,X_1)$ with the sign positive on round
spheres, evaluated on local bases mapped by $C_E$. All statements about minima below concern this
numerator in the specified bases. The area factor for sectional curvature is positive.

\subsection{The two families of flat planes}
For two columns $U,V$ the submersion formula for a horizontal lift
$\widetilde U,\widetilde V$ reads
\[
 N_{\mathrm{base}}(d\Psi\,\widetilde U,d\Psi\,\widetilde V)
 =N_{\mathrm{total}}(\widetilde U,\widetilde V)
 +\tfrac34\big|[\widetilde U,\widetilde V]^{\mathrm{vert}}\big|^2 .
\]
The bracket is evaluated using local horizontal extensions. The formula
also holds for the composite quotient. All the product terms are
nonnegative when $E=TI$. The only zero flags have split horizontal columns
\begin{equation}\label{eq:2.3}
U=(x,0),\qquad V=(0,y),\qquad
 |x|=|y|=1,\quad A=\mu_p x,\quad B'=\mu_q y,\quad [A,B']=0.
\end{equation}
Indeed the two Berger sphere projections of a horizontal lift of a zero plane must each have rank at
most one. The pair has rank two, so one can choose split columns. Each is horizontal for the
corresponding Hopf projection. Indeed a split lift with Hopf speeds
$(v_1,0)$ is perpendicular to the kernel generator $(ibp,-iaq)$
precisely when $dbv_1=0$, and the other gives $-dav_2=0$.
Here $ab\ne0$. The group bracket then
gives commutation. Conversely a horizontal flat upstairs is
\[
(r,s)\longmapsto(e^{rA}p',e^{sB'}q',
                      \exp[-T(rA+sB')]),
\]
where $p',q'$ represent the specified point of $X$. The sphere
curves are horizontal great circles, hence remain geodesics for
the Berger metrics by their horizontal lifts to the round products.
Their Hopf speeds are zero and their moments are constant since
$\operatorname{Ad}_{e^{rA}}A=A$ and similarly for $B'$. In the
group the two commuting generators give a flat with those cancelling
momenta. Thus the displayed surface is horizontal everywhere and
each straight line in its parameters is a geodesic in the product.
The projected columns are independent by invertibility of $C_E$.
Projection of horizontal geodesics proves that all constant
combinations are geodesic fields on the immersed surface. Polarization
and zero torsion give parallel columns and a totally geodesic flat.

The matrix $A$ in \eqref{eq:2.3} has simple spectrum $i,-i,0$,
since $Ap=x$, $Ax=-p$ and $A$ kills the orthogonal complement of
their complex span. The unit eigenvectors for $i,-i$ there are
$(p-ix)/\sqrt2,(p+ix)/\sqrt2$. Conversely take any such skew-Hermitian
matrix and a unit $p$ with components of magnitude $1/\sqrt2$ on its
two nonzero eigenlines and zero on its kernel. Then $x=Ap$ has norm
one, $p^*x=0$ and $Ax=-p$, so $\mu_p x=A$ by agreement on the
orthogonal decomposition. Modulo common phase the choice of $p$
is one circle, parametrized by $[e^{rA}p]$ with period $\pi$. Two commuting moments have common eigenlines. If
their kernels agree one can take $B'=A$. Call this family $\mathcal C$. Otherwise choose the signs
giving $+i$ on the shared nonzero eigenline. This gives the family $\mathcal D$, on which a unitary
frame takes the data to
\begin{equation}\label{eq:2.4}
A_1=i\operatorname{diag}(1,-1,0),\quad
 A_2=i\operatorname{diag}(1,0,-1),\quad
 p_*=(e_1+e_2)/\sqrt{2},\quad q_*=(e_1+e_3)/\sqrt{2} .
\end{equation}
In the distinct case the phases of the second and third columns
relative to the first realize the two positions independently.
In the common case the two positions on the same projective
geodesic are free. We call the choice of unit split directions
together with the point of $X$ a \emph{mark}. On $\mathcal D$ the
sign convention is unique. On $\mathcal C$ both directions may
be reversed simultaneously.

The parametrization by the three ordered orthogonal eigenlines,
the two positions and the tensor phase gives dimension $6+2+1=9$.
In fact the space of ordered lines is $\mathrm U(3)/\mathrm U(1)^3$.
For a single marked tangent $(p,x)$ the spectral lines of
$xp^*-px^*$ recover the frame of lines and the position $[p]$
recovers the remaining circle coordinate. The inverse takes the
line $[p]$ to the tangent represented by $Ap$. These maps are smooth
on local choices of phases, since all the spectral projections are
polynomials in $A$ for this fixed simple spectrum. On a split plane
the projections to the two factors recover its two lines smoothly
by constant rank. After the free simultaneous reversal on $\mathcal C$
these give smooth compact embedded submanifolds of the bundle of
two-planes. In particular there is no singular stratum at coincident
or orthogonal projective points in the \emph{marked} family.

\subsection{Nondegeneracy in the normal directions}
We give coordinates in which the lower Hessian bound is uniform as
$\tau\downarrow0$. At a nearby flag the two projections to the base
are no longer necessarily of rank one. We use columns of the form
\[
 U=(x,v,z_U),\qquad V=(u,y,z_V),\qquad
 |x|=|y|=1,\quad u\perp_{\mathbb R}x,\quad v\perp_{\mathbb R}y .
\]
These normalizations determine a smooth local choice of basis.
At a split plane, changing the columns infinitesimally by
$(\alpha U+\beta V,\gamma U+\delta V)$ changes the two
half squared norms and the two orthogonality equations by
$(\alpha,\delta,\gamma,\beta)$ in that order. Apply the implicit
function theorem with signs fixed locally. The point, the two
marked tangents and the eight entries $u,v,z_U,z_V$ thus give
coordinates before imposing commutation.

Use the two single-factor moments $\mu_p x,\mu_q y$, excluding
the transverse components for this coordinate construction. In a
local eigenframe of the first, order the eigenlines of the second
by the permutation at the central flag. The second frame
of lines relative to the first is given near that flag by $\exp L$
for a unique small skew-Hermitian $L$ with zero diagonal, by the
local coordinates on $\mathrm U(3)/\mathrm U(1)^3$. Keep the two
position coordinates in the two marked tangent descriptions fixed
when varying $L$. Thus six real entries of $L$, six entries of $u,v$
and two momenta give fourteen transverse coordinates $\xi$. Their
zero set is exactly the local marked family. This also accounts for
the dimension $9+2(9-2)=23$ of the flag bundle.

Write $Q_0(\xi)$ for the quadratic Taylor term of the unperturbed
numerator at the central flag. For the two round factors the first
variation of the exterior product of the lifted columns in the
first sphere is $x\wedge(u+ia z_Vp)$, and in the second it is
$(v+ib z_Uq)\wedge y$. Here the variables denote the infinitesimal
changes at $\xi=0$. In these expressions the variations of the
longitudinal columns disappear because they are wedged against
zero at the center. The orthogonality conditions ensure the squares
of these first variations are $|u|^2+a^2z_V^2$ and
$|v|^2+b^2z_U^2$, respectively. The curvature numerator of a unit round sphere
is the squared exterior norm. The group term at $E=TI$ is
$T^3|[\mu U,\mu V]|^2/4$, by bi-invariance. O'Neill's formula
therefore gives
\[
 Q_0(\xi)\ \ge\
 |u|^2+a^2z_V^2+|v|^2+b^2z_U^2+
 \frac{T^3}{4}\big|d[\mu U,\mu V](\xi)\big|^2 .
\]
For $u=v=0$ and zero momenta the last differential is
$[A,[L,B']]=-[[L,A],B']$. In the common eigenframe its
$(i,j)$ entry multiplies $L_{ij}$ by a signed product of the two
eigenvalue differences, each of modulus at least one for $i\ne j$.
Hence
\[
 |L|\le C\big(|d[\mu U,\mu V](\xi)|+|u|+|v|+|z_U|+|z_V|\big).
\]
The constant is uniform in $\tau$ because the moment formula
is linear in $z$ with bounded coefficients. It follows that
$Q_0(\xi)\ge c_*|\xi|^2$ with $c_*>0$ independent of small $\tau$
and $T$ near one. All constants here may depend on $a,b$.

\section{Three variation formulas}\label{sec:3}

Write $E=TI+\epsilon D$, with $D$ self-adjoint. Asymptotics in $\epsilon$ will be taken with $\tau$
fixed. Norm bounds without $\tau$ in this section are uniform for $T$ near one.

\subsection{The group contribution}\label{sec:3.1}

The moment matrices in this calculation are the full moments
$A=\mu U,\ B'=\mu V$ of the two source columns. They include the
vertical terms when we differentiate in the transverse variables. In the following algebraic calculation
use $R_0$ for a sum of brackets, reserving $R$ for curvature. Put
\[
\begin{gathered}
 M=[A,B'],\qquad u=[DA,B'],\quad v=[A,DB'],\quad R_0=u+v,\\
 C=[DA,DB'],\qquad x_0=[DA,A],\qquad y_0=[DB',B'],\\
 K_D=-\langle R_0,C\rangle+\langle u,Du\rangle+\langle v,Dv\rangle
           +\langle u,Dv\rangle-\langle x_0,Dy_0\rangle .
\end{gathered}
\]
At a central flag, by which we mean a flag in \eqref{eq:2.3},
\begin{equation}\label{eq:3.1}
N_{g_{\tau,E}}(C_EU,C_EV)=\epsilon^3 K_D(A,B')+O_\tau(\epsilon^4),
 \qquad d_\perp N=O_\tau(\epsilon^2).
\end{equation}
Here $d_\perp$ is the derivative in the fourteen transverse
directions of Section~\ref{sec:2}. We use $\lvert F\rvert_{E^{-1}}^2
=\langle F,E^{-1}F\rangle$ on the group. The coefficient $K_D$ obeys
the squared determinant change of basis law on a commuting two-space.

Put $M_E=[EA,EB']$, $P_E=[EA,B']+[A,EB']$, $J_E=[EA,B']-[A,EB']$. The Koszul formula for left-invariant fields gives
\[
\nabla_F G=\tfrac12[F,G]+\tfrac12 E([F,E^{-1}G]+[G,E^{-1}F]).
\]
Set $F=-EA$, $G=-EB'$ and write $(\, ,\,)_E$ for the group metric
at the identity. Take the convention
$R(F,G)=[\nabla_F,\nabla_G]-\nabla_{[F,G]}$. Then
\[
 \begin{aligned}
 \nabla_FG&=\tfrac12(M_E+EJ_E),&\qquad \nabla_GF&=\tfrac12(-M_E+EJ_E),\\
 \nabla_FF&=\epsilon E x_0,& \nabla_GG&=\epsilon E y_0 .
 \end{aligned}
\]
The inner products of left-invariant fields are constant.
Expanding $R(F,G)G$ and using metric compatibility therefore gives
\[
 N_{\mathrm{grp}}
 =-(\nabla_GG,\nabla_FF)_E+(\nabla_FG,\nabla_GF)_E
      -(\nabla_{M_E}G,F)_E .
\]
Koszul and invariance of the trace give
$2(\nabla_{M_E}G,F)_E=|M_E|_{E^{-1}}^2-\langle M_E,P_E\rangle$.
Substitution yields
\[
 N_{\mathrm{grp}}=
 \tfrac12\langle M_E,P_E\rangle-\tfrac34 |M_E|_{E^{-1}}^2+
 \tfrac14\langle J_E,EJ_E\rangle-\epsilon^2\langle x_0,Ey_0\rangle .
\]
Here $M_E=T^2M+T\epsilon R_0+\epsilon^2C$,
$P_E=2TM+\epsilon R_0$ and $J_E=\epsilon(u-v)$.

Invariance of the trace and Jacobi give
\[
 \begin{aligned}
 \langle u,v\rangle+\langle x_0,y_0\rangle
 &=\langle DA,[B',[A,DB']]+[A,[DB',B']]\rangle\\
 &=\langle DA,[DB',M]\rangle=\langle M,C\rangle .
 \end{aligned}
\]
In particular, on adding $\tfrac34|EP_E-M_E|_{E^{-1}}^2$
to $N_{\mathrm{grp}}$, we obtain the polynomial
\[
 \tfrac34\langle P_E,EP_E\rangle-\langle M_E,P_E\rangle
 +\tfrac14\langle J_E,EJ_E\rangle-\epsilon^2\langle x_0,Ey_0\rangle .
\]
For example the part of the $\epsilon^2$ coefficient that
is quadratic in the first-order brackets is
\[
 T\big(-\tfrac14|u+v|^2+\tfrac14|u-v|^2-\langle x_0,y_0\rangle\big)
 =-T\langle M,C\rangle .
\]
Expanding the other terms and subtracting the square gives
\[
\begin{aligned}
 &T^3|M|^2+3\epsilon T^2\langle DM,M\rangle
 +3\epsilon^2 T\langle M,DR_0-C\rangle+\epsilon^3 K_D\\
 &\qquad -\tfrac34|T^2 M+2\epsilon TDM+\epsilon^2(DR_0-C)|_{E^{-1}}^2 .
\end{aligned}
\]
On $M=0$ the expression inside the square is $\epsilon^2(DR_0-C)$.
More explicitly, for general $M$ we use
$E^{-1}=T^{-1}I-\epsilon T^{-2}D+O(\epsilon^2)$ in the square.
The constant and linear terms of the squared norm are
$T^3|M|^2+3\epsilon T^2\langle DM,M\rangle$. Thus
\[
 N_{\mathrm{grp}}
 =\tfrac14T^3|M|^2+\tfrac34\epsilon T^2\langle DM,M\rangle
   +O(\epsilon^2)
\]
with a smooth remainder also after one transverse derivative.
Both displayed coefficients have zero differential wherever $M=0$.
The term with $\epsilon^2$ can have a nonzero transverse derivative.
This proves both orders in \eqref{eq:3.1} for the group term. Its
cubic coefficient on a commuting pair transforms by the square of
the determinant because the entire group numerator does so for
every $\epsilon$.

We still have to check the submersion correction. Work on the
Berger product times $\mathrm U(3)$. Each Berger contribution is
zero to first order at the split columns, because its exterior
product of the two velocities vanishes there. For each vertical
generator $K$ with metric dual $\omega_K$, a horizontal extension
of the columns satisfies
\[
 \langle[\widetilde U,\widetilde V],K\rangle_{\rm total}
 =-d\omega_K(\widetilde U,\widetilde V).
\]
The part of $\omega_K$ from the spheres is a sum of pullbacks from
the two separate factors. Its derivative on a split pair vanishes.
The group part for the simultaneous left action is obtained by
pairing its Lie algebra generator with
$\Omega=\operatorname{Ad}_O E^{-1}(O^{-1}dO)$. At the identity,
\[
 \begin{aligned}
 d\Omega(F,G)
 &=[F,E^{-1}G]-[G,E^{-1}F]-E^{-1}[F,G]\\
 &=P_E-E^{-1}M_E=\epsilon^2 E^{-1}(DR_0-C)\qquad(M=0).
 \end{aligned}
\]
The first equality follows by evaluating the derivative on
left-invariant extensions. The kernel circle has no group
component. In a fixed basis of the vertical algebra the squared norm
of the vertical bracket is the quadratic form of the inverse Gram
matrix on these pairings. At fixed $\tau>0$ the inverse is smooth
and bounded with derivatives by freeness and compactness.
All pairings are $O(\epsilon^2)$ at the central flags and have bounded
first transverse derivatives. The squared norm is consequently
$O_\tau(\epsilon^4)$ with derivative $O_\tau(\epsilon^2)$.
This proves \eqref{eq:3.1} for the full numerator.

\subsection{First variation along the marked families}\label{sec:3.2}

Let $\sigma$ be the map from the marked family to its point in $X$.
Write $\sigma^*TX$ for the bundle in which the two velocity fields
take values. On either family take the angular source columns of
\eqref{eq:2.3} or an invertible constant change of their basis.
There are corresponding vector fields $\mathcal X_i$ on the marked data projecting to their actual
images $X_i$ under $C_E$. First move the separate points by the indicated projective geodesics with
their horizontal Hopf lifts, keeping the moments fixed. Then add the infinitesimal simultaneous left
action of $E$ applied to the total moment of the column, acting on all the data. For each constant
combination the projected integral curve is a geodesic. To check this, let the original speeds be
$\alpha,\beta$, let $L=\alpha A+\beta B'$, and take the group geodesic $O(t)$ of initial velocity
$-EL$ from the identity. Its conserved momentum satisfies
\[
\operatorname{Ad}_{O(t)} E^{-1}(O(t)^{-1}O'(t))=-L.
\]
This is the conservation law for the Killing fields of left
translations. The two sphere components have zero Hopf speed and
constant combined moment $L$, so the product geodesic stays
horizontal. Its projection moves the points by the separate
geodesics followed by $O(t)^{-1}$. In the moving frame the two
moments are conjugated by $O(t)^{-1}$ and
$-O(t)^{-1}O'(t)=E\operatorname{Ad}_{O(t)^{-1}}L$.
This is exactly the differential equation for the stated field.
It holds for every constant combination of the columns.

At $\epsilon=0$ write the fields as $Z_i$. The separate motions
commute, are unitary equivariant and keep both moments fixed.
The added motions at $TI$ are generated by commuting moments and
preserve both of them as well. Hence $[Z_1,Z_2]=0$. To see why the
additional fields $W_i$ in $\mathcal X_i=Z_i+\epsilon W_i$ commute
with $Z_j$, express $W_i$ in a fixed basis of fundamental fields
of the left action. Each such field commutes with $Z_j$ by
equivariance, and its coefficient is a linear function of the
moments, which $Z_j$ kills. Thus
\[
 [\mathcal X_1,\mathcal X_2]=\epsilon^2[W_1,W_2].
\]
On $\mathcal C$ both split moments are $A$ upon choosing the signs,
so $W_1,W_2$ are proportional with constant coefficients, also
after a constant basis change. The bracket there is identically zero.

For angular entries $h_{ij}=H_E(X_i,X_j)$ put
\[
G_{\mathcal X}h=\mathcal X_1\mathcal X_2h_{12}
                -\tfrac12\mathcal X_1^2h_{22}-\tfrac12\mathcal X_2^2h_{11}.
\]
The linear variation of the central numerator in direction $H_E$ is
\begin{equation}\label{eq:3.2}
G_{\mathcal X}h+O_\tau(\epsilon^2).
\end{equation}
To prove this, use the pullback connection $\nabla^\sigma$.
For brevity $X_i=d\sigma\,\mathcal X_i$ and the connection is
that of the current background metric. Polarization of the geodesic equation makes
$\nabla^\sigma_{\mathcal X_i}X_j$ skew in $i,j$, and zero torsion
identifies its skew difference with $d\sigma[\mathcal X_i,\mathcal X_j]$.
Consequently
\[
 \begin{aligned}
 \nabla^\sigma_{\mathcal X_i}X_j
 &=\tfrac12d\sigma[\mathcal X_i,\mathcal X_j],\\
 R(X_i,X_j)X_k
 &=\big([\nabla^\sigma_{\mathcal X_i},\nabla^\sigma_{\mathcal X_j}]
       -\nabla^\sigma_{[\mathcal X_i,\mathcal X_j]}\big)X_k
 =O_\tau(\epsilon^2).
 \end{aligned}
\]
These estimates hold with derivatives on the marked data. When the
bracket is identically zero the commuting flows project to immersed
flats with parallel columns. The two left sides then vanish exactly.
This applies on $\mathcal C$ for every $E$ and on both families at $TI$. For $S=\partial_s\nabla^{g+sH}|_0$, Koszul gives
\[
2g(S(V,W),L)=(\nabla_VH)(W,L)+(\nabla_WH)(V,L)-(\nabla_LH)(V,W).
\]
Pairing $S(X_2,X_2)$ and $S(X_1,X_2)$ with $X_1$ gives $\mathcal X_2h_{12}-\mathcal X_1h_{22}/2$ and
$\mathcal X_2 h_{11}/2$, respectively, up to the same order. Apply the curvature derivative
$(\nabla_{X_1}S)(X_2,X_2)-(\nabla_{X_2}S)(X_1,X_2)$ and add $H(R(X_1,X_2)X_2,X_1)$. Differentiating the pairings incurs
only the indicated error since every differentiated column contributes
$O_\tau(\epsilon^2)$. This proves \eqref{eq:3.2}. On the parallel
flats the same proof is exact.

\subsection{Minimization over moving planes}\label{sec:3.3}

At $\epsilon=0$ use angular fields $Z_1,Z_2$. Denote differentiation with respect to the actual tensor phase by a dot. Put
\[
\mathcal F(h)=\dot h_{12}^{\,2}-\dot h_{11}\dot h_{22}.
\]
Suppose a fixed horizontal variation satisfies the two identities
\begin{equation}\label{eq:3.3}
Z_1 h_{2j}=Z_2 h_{1j}\qquad(j=1,2).
\end{equation}
We call these the angular Codazzi identities. Commutation gives
\[
 2G_Zh=Z_1(Z_2h_{12}-Z_1h_{22})
       +Z_2(Z_1h_{12}-Z_2h_{11})=0 ,
\]
so the central linear term is zero. The coefficient of $s^2$ in
the minimum of the numerator of
$g_{\tau,TI}+sH_{TI}$ along each normal disk is
\begin{equation}\label{eq:3.4}
A_\tau(T,h)=\frac{\mathcal F(h)}{4\tau}+O(1).
\end{equation}
This is a coefficient in the chosen angular basis. For example a change from $U,V$ to $U+V,-U+V$
multiplies the numerator by four. We give the estimates to include tilts with vertical velocities of
size $1/\tau$.

In this subsection the horizontal tensor is fixed independently
of $\tau$, or belongs to a smoothly bounded family, and all estimates
are in finitely many local frames. We give the argument in four steps.

\smallskip
\noindent\emph{The collapsing background.}
The horizontal spaces of \eqref{eq:2.1} are independent of $\tau$ and invariant under the circle.
The vertical coefficient is $\tau+O(\tau^2)$ with all derivatives. This follows from
\[
g_{\tau,E}(V,W)=g_\tau(V,W)-
       \langle(E^{-1}+\mu\rho)^{-1}\mu V,\mu W\rangle
\]
on fixed vertical velocities, since both moments are $O(\tau)$.
The displayed identity follows by multiplying
$I-\rho(E^{-1}+\mu\rho)^{-1}\mu$ by $C_E$. The inverse is smooth
down to $\tau=0$ because $\mu\rho$ is positive semidefinite there
and $E^{-1}$ is positive definite. In a basic horizontal frame
$B_i$ together with $V=\partial_\phi$, the horizontal metric is
the pullback of the deformed base metric, $[V,B_i]=0$ and all
bracket coefficients are independent of $\tau$. The only unbounded
entry of the inverse metric is the vertical one,
$g(V,V)^{-1}=\tau^{-1}+O(1)$. Nevertheless the background connection
coefficients and their derivatives are bounded. In
Koszul with last argument vertical, the horizontal metric has zero vertical derivative, and the
remaining terms are $O(\tau)$. Raising the vertical index cancels that factor. Also $\nabla_X
V=O(\tau)$ for a basic horizontal $X$ in the same frame. For its vertical component use
$Xg(V,V)=O(\tau^2)$ and for its horizontal components use the vertical bracket pairing. All these
bounds hold with derivatives.

\smallskip
\noindent\emph{The coefficient at a fixed plane.}
Write $g=g_{\tau,TI}$ and $H=H_{TI}$. Fix a local angular flat.
Rotating its fiber coordinate gives a family of parallel lifts.
The fields on the marked family commute with phase rotation. In
particular, $\partial_\phi$ differentiates the entries of $H$
with the angular vectors transported by this rotation. Let
$L_{ij}$ be the derivative at zero of its second fundamental form under the variation. In lowered
coordinates,
\[
g(L_{ij},V)=-\dot h_{ij}/2.
\]
Indeed $V$ remains normal for all $g+sH$ since $H(V,\cdot)=0$.
In the Koszul expression for $2g(S(X_i,X_j),V)$ the terms containing
$\nabla_{X_i}V$ and $\nabla_{X_j}V$ cancel those containing
$\nabla_V X_i$ and $\nabla_V X_j$, by commutation. The remaining
term is $-Vh_{ij}$. The projection onto the normal space can be
differentiated without an extra term, since
$\nabla_{X_i}X_j=0$ at $s=0$. All lowered components of $L$ are
bounded. Indeed the lowered connection variation $g(S(X_i,X_j),\cdot)$
is bounded by the first-variation formula. To project away its
tangential part requires only the inverse of the angular Gram
matrix. That matrix is uniformly positive by the lift formula
of Section~\ref{sec:2}, since the angular source columns already
have a fixed positive definite Gram matrix for $g_\tau$. Thus the intrinsic curvature numerator
on the parametrized flat has bounded coefficient of $s^2$, since its
metric entries and their first two angular derivatives are uniformly
bounded and its inverse stays bounded. By the Gauss equation the
ambient numerator equals the intrinsic numerator plus
$|\mathrm{II}_{12}|^2-\langle\mathrm{II}_{11},\mathrm{II}_{22}\rangle$.
Since the background second fundamental form is zero, the coefficient
of $s^2$ from those two terms is
\[
 |L_{12}|^2-\langle L_{11},L_{22}\rangle
 =\frac{\dot h_{12}^{\,2}-\dot h_{11}\dot h_{22}}{4g(V,V)}
     +O(1)=\frac{\mathcal F(h)}{4\tau}+O(1).
\]
Only the vertical component of each $L_{ij}$ can give a negative
power of $\tau$.

\smallskip
\noindent\emph{The derivative in the transverse directions.}
We use the covariant curvature tensor
\[
 \mathcal R_s(F,G,H_1,H_2)=(g+sH)(R^{g+sH}(F,G)H_1,H_2)
\]
and write $\mathcal R'_0$ for its derivative at $s=0$. On fixed smooth
velocities $\mathcal R'_0$ and its first derivatives are bounded
uniformly in $\tau$. Indeed the variation formula expresses it using
$H(R(\cdot,\cdot)\cdot,\cdot)$ and the covariant derivative of the
lowered tensor $g(S(\cdot,\cdot),\cdot)$. Neither operation raises
an index of the variation. The only potentially
unbounded argument in a normal derivative comes from a vertical momentum, contributing a fixed
multiple of $V/\tau$ plus a bounded vector. Explicitly,
$C_{TI}(V/\tau)=V/\tau+\rho T\mu(V/\tau)$ and the last summand is
bounded. Differentiation of a horizontal source column or of the center
point involves no such term. By the curvature symmetries it suffices
to prove $\mathcal R'_0(X_i,X_j,X_k,V)=O(\tau)$.
Differentiate the Codazzi equation for the fixed immersion.
The background second fundamental form and $R(X_i,X_j)X_k$ vanish.
Set $\ell_{ij}=g(L_{ij},\cdot)$ along the flat.
For our curvature convention the normal pairing is
\[
 \begin{aligned}
 \mathcal R'_0(X_i,X_j,X_k,V)
 &=g(\nabla^\perp_{X_i}L_{jk}-\nabla^\perp_{X_j}L_{ik},V)\\
 &=Z_i\big(\ell_{jk}(V)\big)-Z_j\big(\ell_{ik}(V)\big)
    -\ell_{jk}(\nabla_{X_i}V)+\ell_{ik}(\nabla_{X_j}V)\\
 &=-\tfrac12\partial_\phi(Z_i h_{jk}-Z_j h_{ik})+O(\tau)
 =O(\tau).
 \end{aligned}
\]
In this formula the differentiated tangential and normal connections
act on the zero background second fundamental form. The remaining
pairings follow by differentiating $g(L_{jk},V)$ along the flat.
The error is $O(\tau)$ since $\nabla_{X_i}V=O(\tau)$ is paired with
the bounded \emph{lowered} components of $L_{jk}$. The commutation of
$Z_i$ with $\partial_\phi$ and \eqref{eq:3.3} cancel the leading
term. Thus even the $V/\tau$ argument contributes only $O(1)$.
This bounds the full transverse gradient of the linear variation.

\smallskip
\noindent\emph{The loss from minimizing.}
Write the Taylor polynomial through degree two as $\xi^t Q_0\xi+s\,b^t\xi+s^2 c$ with $\xi$ normal.
By the positive normal Hessian and the implicit function theorem the minimum has quadratic
coefficient $c-b^tQ_0^{-1}b/4$. Indeed the minimizing coordinates
are $-s Q_0^{-1}b/2+O_\tau(s^2)$. Here $Q_0$ also denotes the
matrix of the unperturbed quadratic term. Its inverse is uniformly
bounded by Section~\ref{sec:2} and $b=O(1)$ by the preceding step.
Thus the loss is bounded, proving
\eqref{eq:3.4}. At each fixed $\tau$ this coefficient depends continuously on the family of
extensions and on $T$, even for variations satisfying only $G_Zh=0$. In that case a bound uniform as
$\tau\to0$ is not asserted.

The coefficient is well defined on the marked family despite the
use of local transverse disks. At $s=0$ the numerator and its full
differential vanish along that family, so its Hessian kills tangent
vectors in either slot. The linear variation is zero along the family
whenever $G_Zh=0$, so its differential kills the same tangents.
Accordingly $Q_0$ and $b$ descend to the quotient of the tangent
space of the flag bundle by the tangent space of the family. The
contraction $b^tQ_0^{-1}b$ is unchanged by a change of complement.
A new extension of the same central basis multiplies the numerator
by a smooth factor equal to one at the center, leaving its degree-two
Taylor polynomial unchanged. This also covers simultaneous reversal
of the two central columns. Hence the coefficients obtained from
the charts define a smooth function for each fixed $\tau$.

More generally, if the normal gradient of a small deformation at the center is $b_*$, and its normal
quadratic part tends to $Q_0$, its minimum is the central value minus $b_*^t
Q_0^{-1}b_*/4+o_\tau(|b_*|^2)$. This follows by integrating the Hessian along the segment to the
unique nearby critical point. More explicitly, on a sufficiently
small closed disk the Hessian is uniformly positive definite, and the
mean Hessian from the center to the critical point tends to $2Q_0$.
Thus the critical point is $-Q_0^{-1}b_*/2+o_\tau(|b_*|)$.
Substitute this into Taylor's formula with integral remainder.
If $b_*=0$ the minimum is exactly the central value. The estimates
are uniform over the compact marked family by a finite covering.
In particular the remainder can be bounded by a quantity tending
to zero times $|b_*|^2$, even where the gradient vanishes.

\section{The distinct family and the choice of the group metric}\label{sec:4}

On $\mathcal D$ write the marked data as $(g,\phi)$, where $g\in\mathrm U(3)$ takes the frame in
\eqref{eq:2.4} to the current one, and the point over the lines is
\[
e^{i\phi}(gp_*)^a(gq_*)^b.
\]
The identification is $(g,\phi)\sim (e^{it}g,\phi-mt)$. The signs in \eqref{eq:2.4} are fixed by the
shared positive eigenline. Put $w=(1,-1,-1)^t/\sqrt{3}$. Over each point in the image of $\mathcal D$ the marks form
the circle
\begin{equation}\label{eq:4.1}
g\mapsto g\exp(isww^*),\qquad \phi\ \text{fixed}.
\end{equation}
Indeed the two nonorthogonal lines have a common phase on their span, which has already been divided
out. The stabilizer of the two vectors $p_*,q_*$ in $\mathrm U(3)$
is exactly the unitary group of their orthogonal complement
$\mathbb Cw$. The right action in \eqref{eq:4.1} is free even after
the scalar identification, since a matrix fixing both vectors
can be scalar only if it is the identity. Thus the point map on
$\mathcal D$ is a circle bundle over the locus $c=1/4$, where
$c=|p^*q|^2$. Conversely any two lines with this value of $c$ have
representatives with Gram matrix equal to that of $(p_*,q_*)$,
and the remaining tensor phase is free. Let $\mathcal B_j$ denote
the smooth functions whose restrictions to the circles
\eqref{eq:4.1} have only frequencies $-j,\ldots,j$.
We allow complex values when solving linear equations.

\subsection{Which angular entries extend to tensors}
Let $\nabla_1c,\nabla_2c$ denote the partial gradients in the
two source factors. They are nonzero for $0<c<1$.
For example
\[
 \nabla_1c=2(I-pp^*)qq^*p,\qquad
 \nabla_2c=2(I-qq^*)pp^*q .
\]
In particular $c=1/4$ is a regular level. An array on $\mathcal D$
means the three entries on $(U,V)$ obtained by applying
\eqref{eq:2.2} to $(C_EU,C_EV)$.

\begin{lemma}\label{distinct-extension}
Every real symmetric array with entries in $\mathcal B_2$ is the
restriction of a smooth horizontal tensor. The extension can be
chosen linearly, continuously in the smooth topology, with support
in an arbitrarily small neighborhood of $c=1/4$. More precisely, the source form $\mathcal H$ in
\eqref{eq:2.2} may be chosen to satisfy
\[
 \mathcal H((\nabla_1 c,0),\cdot)=
 \mathcal H((0,\nabla_2 c),\cdot)=0.
\]
Equivalently, if $U_i$ is the $\theta$-horizontal lift of the
corresponding source gradient, then $H_E(C_E U_i,\cdot)=0$.
\end{lemma}
\begin{proof}
Over a fixed physical point write $x_*=i(e_1-e_2)/\sqrt2$ and
$y_*=i(e_1-e_3)/\sqrt2$. With $J=ww^*$ the first angular vector is
\[
 x(s)=g(I-J)x_*+\cos s\,gJx_*+\sin s\,igJx_*
\]
and there is the analogous formula for $y(s)$. The three coefficients
are linearly independent over $\mathbb R$ since
$|w^*x_*|^2=|w^*y_*|^2=2/3$. They are orthogonal to the respective
partial gradients. Indeed $w$ is orthogonal to both representatives,
and $\operatorname{Re}(x_*^*q_*)=\operatorname{Re}(p_*^*y_*)=0$
with $p_*^*q_*=1/2$. Each triple therefore spans the corresponding
three-dimensional real orthogonal complement.

Use the dual bases on the two complements. Evaluating a symmetric
bilinear form in either pure block, or an arbitrary bilinear form
in the mixed block, produces arbitrary linear combinations of
products of $1,\cos s,\sin s$. These include
$1,\cos s,\sin s,\cos 2s,\sin 2s$. The two pure blocks and the mixed
block are independent. In local sections of the mark circle the
coefficients of the five Fourier modes are smooth functions of
the physical point, and the preceding recipe gives smooth linear
right inverses. A partition of unity on the level set combines
these inverses. Extend off the level set by parallel transport
in a tubular neighborhood, project both arguments off their
respective partial gradients, and multiply by a cutoff equal to
one at $c=1/4$. All these operations are linear and continuous.
\end{proof}

\noindent\textbf{Effect on the common family.}
For a regular pair of lines the unique common moment up to sign is
\[
 A=\frac{[qq^*,pp^*]}{\sqrt{c(1-c)}} .
\]
Indeed this operator is zero off the complex span of $p,q$, and
$Ap$ and $Aq$ are respectively the first normalized partial gradient
and the negative of the second. For uniqueness note that the plane
of any common moment contains both independent vectors. Its geodesic
through $[p]$ consists of $[\cos r\,p+\sin r\,Ap]$. The representative
of $[q]$ having positive real inner product with $p$ determines this
direction up to sign. Thus on $0<c<1$ the common source plane is a
smooth section over $X$.

Let $\Delta$ be any linear combination of the extensions in
Lemma~\ref{distinct-extension}, interpreted by \eqref{eq:2.2},
and suppose that adding it leaves a Riemannian metric. At a common
flag write $X_1,X_2$ for the actual angular columns. They are the
images of the source gradient directions or their constant
combinations. Then at each point of the flat
\[
 \Delta(X_i,\cdot)=0,\qquad
 (\nabla_L\Delta)(X_i,X_j)=0
\]
for every ambient $L$. For the second assertion, locally extend
$X_i,X_j$ by the smooth section just described and differentiate
$\Delta(X_i,X_j)=0$. Both terms differentiating a column vanish
by the first assertion. The same identities hold near the endpoints
by the support condition. Also
$(\nabla_{X_i}\Delta)(X_j,L)=0$ by differentiation along the flat,
since $\nabla_{X_i}X_j=0$. The exact connection difference formula
\[
 2(g_{\tau,E}+\Delta)((\nabla^{g_{\tau,E}+\Delta}-\nabla)_{X_i}X_j,L)
 =(\nabla_{X_i}\Delta)(X_j,L)+(\nabla_{X_j}\Delta)(X_i,L)
   -(\nabla_L\Delta)(X_i,X_j)
\]
therefore preserves all the common parallel columns.

In particular $R(X_1,X_2)X_i=0$ for the modified metric. The
curvature symmetries imply that the differential of the numerator
in the plane variables vanishes. On $0<c<1$ its restriction to the
section is identically zero, so its differential in the point
variables vanishes as well. The regular marks are dense in the
common family, since either position on the geodesic can be varied.
Continuity proves this criticality also at the endpoints.

Write $R_i$ for right multiplication of column $i$ of $g$ by phase at unit speed and
$\Phi=\partial_\phi$. At $E=TI$ the two angular fields are
\begin{equation}\label{eq:4.2}
Z_1(T)=TR_1-(T+2)R_2+a\Phi,\qquad
 Z_2(T)=TR_1-(T+2)R_3+b\Phi .
\end{equation}
For example at the reference frame rotating column two at speed
$-2$ moves the first point with velocity $A_1p_*-ip_*$ and fixes the second. The phase speed $a$ compensates the extra multiple of $ip_*$. The group part adds
$T A_1$ on the frame. The second formula is identical with the two roles interchanged. The
additional $W_i$ for $E=TI+\epsilon D$ act on $g$ by $D(\operatorname{Ad}_g A_i)g$, keeping $\phi$
fixed.

\subsection{A group operator with a controlled zero set}\label{sec:4.1}

Fix a real unit vector $u_*=e_1$ and let $P$ be projection onto
$\mathfrak h=\mathfrak{su}(u_*^\perp)$, acting by zero on the line of $u_*$. Put
\[
b_i=u_*^* g e_i,\qquad
     S_i=\{b_i=0\},\qquad S=\bigcup_i S_i .
\]
By the formula of Section~\ref{sec:3}, $K_P=|[PA,PB']|^2$. Indeed
$P[H,X]=[H,PX]$ for $H\in\mathfrak h$, since both $\mathfrak h$
and $\mathfrak h^\perp$ are invariant under $\operatorname{ad}_H$.
In particular $Pu=Pv=[PA,PB']$ and $Px_0=Py_0=0$ for $D=P$.
The zero set on $\mathcal D$ is exactly $S$. To see this, write $v_i=(I-u_*u_*^*)ge_i$ and $H_i=v_i v_i^*$ on
$u_*^\perp$. These are the compressions of the three eigenprojections
and $\sum_i H_i=I_{u_*^\perp}$. Their traceless parts sum to zero.
Hence $PA,PB'$ span $i$ times the span of all three traceless
parts, since $A,B'$ correspond to the differences with indices
$(1,2)$ and $(1,3)$. Removing traces does not affect commutation.
Two nonzero rank-one Hermitian matrices in a two-space commute
exactly when their ranges coincide or are perpendicular. If all three are nonzero and commute, two ranges must be orthogonal,
since a single common range cannot span the identity. Their inner product
before normalization is the negative product of the components along $u_*$ with one conjugated. A
zero compression also implies two eigenlines perpendicular to $u_*$. Conversely, if one eigenline is perpendicular to $u_*$,
the other two compressions have range in its perpendicular line
in $u_*^\perp$. Thus they all commute.

For $D_0$ supported on $\mathfrak h$, meaning $D_0=P D_0 P$, all expressions for $K_{D_0}$ use only
$PA,PB'$. For example a bracket with an entry in $\mathfrak h$ projects to the bracket with the
projected other entry. The polynomial on $\mathfrak h\times\mathfrak h$ so obtained is a quadratic
form in the wedge. One verification is to use the group numerator formula of Section~\ref{sec:3} on
$\mathfrak h$ at $T=0,\epsilon=1$. For an invertible positive $L$ on $\mathfrak h$ it gives the
identity
\[
K_L(X,Y)=N_{L^{-1}}(-LX,-LY)+
 \tfrac34|L([LX,Y]+[X,LY])-[LX,LY]|_{L^{-1}}^2 .
\]
For this identity one can use the completed square for positive $E=L$ directly, without varying
through $E=0$. Both terms on the right are quadratic on the wedge. At $L=I$ the result is $|[X,Y]|^2$, positive definite on
$\Lambda^2\mathfrak{su}(2)$ because the bracket is an isomorphism
from this three-dimensional space to $\mathfrak{su}(2)$. For instance,
the brackets of successive elements of the basis
\[
 \begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&i\\i&0\end{pmatrix}
\]
are twice the remaining elements in cyclic order. Thus for any $D_0$ sufficiently close
to $P$ within the supported operators, $K_{D_0}\ge0$ with the same zero set $S$.

Choose the two real rows $r_1=(1,t,t^2)$ and $r_2=(1,2t,4t^2)$ with $t=1/10$. Let
\begin{equation}\label{eq:4.3}
n=(2\ell,\ell+1,2\ell-1),\qquad
 f_k(g)=\prod_{i=1}^3(r_k g e_i)^{k n_i}\quad(k=1,2),
 \qquad B_0=\tfrac12(|f_1|^2+4|f_2|^2).
\end{equation}
Let $L$ now denote orthogonal projection onto the real skew matrices. We claim that on $S\cap\{B_0=0\}$
\begin{equation}\label{eq:4.4}
\left.\frac{d}{d\gamma}K_{P+\gamma L}\right|_0>0 .
\end{equation}
Indeed each of the three real rows $u_*^*,r_1,r_2$ annihilates some column. Assign one such column
to each. Three different assigned columns would give
$1=\sum |b_i|^2\le t^2+t^4+4t^2+16t^4<1$, since
$|b_i|\le|r_k-u_*^*|$ whenever $r_kge_i=0$. A single column for all three is excluded by linear independence. Two rows
therefore determine one column uniquely up to phase, and the remaining row determines the second in
its perpendicular plane. The third row is not parallel to the first column because the rows have
nonzero pairwise inner products. All three lines thus have real representatives and the list of
unordered frames is finite. Exactly one column is perpendicular to $u_*$. In fact if two were, the
remaining one would be parallel to $u_*$, and the two nonzero projections of $r_1,r_2$ onto
$u_*^\perp$ would have to be orthogonal, or both annihilate the same line there. They are
independent and nonorthogonal.

Denote the real eigenline projections by $J_1,J_2,J_3$, with $J_1u_*=0$. Change basis in the
commuting plane to $A'=i(3J_1-I),B''=i(J_2-J_3)$. Both are killed by $L$. The matrix $PA'$ has eigenvalues $3i/2,-3i/2$ on $J_1\mathbb C^3$
and its perpendicular line in $u_*^\perp$, and acts as zero on $u_*$.
Also $PB''$ is a multiple of $PA'$, so $[PA',A']=[A',PB'']=0$.
On the other two eigenlines $u_*$ has two nonzero components,
so $B''u_*$ is not a multiple of $u_*$. Thus $[PA',B'']\ne0$.
This bracket is real skew, and its projection under $P$ is
$[PA',PB'']=0$. In the notation of Section~\ref{sec:3} the only
surviving term is $\langle u,(P+\gamma L)u\rangle$, with
$u=[PA',B'']$. We obtain $K_{P+\gamma
L}(A',B'')=\gamma|[PA',B'']|^2$. This proves \eqref{eq:4.4} by the basis change law.

Fix $D_0$ supported on $\mathfrak h$ sufficiently close to $P$ with \emph{three distinct positive
eigenvalues on $\mathfrak h$}. We require the preceding wedge positivity and the strict derivative
\eqref{eq:4.4} at $D_0$, both open conditions. Write $K'=\partial_\gamma K_{D_0+\gamma L}|_0$. By
compactness we can choose $\lambda>0$ and $\eta>0$ such that
\begin{equation}\label{eq:4.5}
K'+\lambda^2 B_0>4\eta\quad\text{on }S.
\end{equation}
Indeed $K'$ has a positive lower bound in a relative neighborhood
of $S\cap\{B_0=0\}$, and $B_0$ has a positive lower bound on
the compact complement in $S$. First increase $\lambda$ on that
complement and then choose $\eta$. Both $K'$ and $B_0$ are unchanged
by the column and fiber phases.

\section{Polynomial angular entries on the distinct family}\label{sec:5}

Write $\Phi=\partial_\phi$ as in Section~\ref{sec:4}. Let $\Xi$ be
normalized Haar averaging over the three column phases and the
tensor phase on $\mathcal D$. This is averaging over the action of
a four-torus with the scalar circle in its kernel. All four fields
commute and have zero integral on derivatives under this average. Our aim is
to construct an angular array $h(T)\in\mathcal B_2^3$, smooth for $T$ near one, with
\begin{equation}\label{eq:5.1}
\begin{aligned}
   G_{Z(T)}h(T)&=0,\\
   h(1)&\text{ satisfies \eqref{eq:3.3}},\qquad
   \Xi\mathcal F(h(1))=B_0 .
 \end{aligned}
\end{equation}
For a fixed transcendental $T$ near one we will also cancel the term linear in $\epsilon$ in
$G_{Z+\epsilon W}h(T)$. The second-order estimate \eqref{eq:3.4} will be used at $T=1$ before
changing $T$.

For $k=1,2$ use functions $e^{ik\phi}Q(z)$ where $z=r_k g$ is a row and $Q$ is a complex homogeneous
polynomial of degree $km$. These descend by the scalar identification. Let $t_0=zw$ be the linear coordinate along the unit vector
$w$ from \eqref{eq:4.1}. Complete it by coordinates $t_1,t_2$
using an orthonormal basis of $w^\perp$. Let $\mathcal V$ be
the full space of homogeneous polynomials of degree $km$ in $z$,
and $V_j\subset\mathcal V$ the subspace of degree at most $j$ in
$t_0$. These give functions in $\mathcal B_j$ since the mark circle
sends $t_0$ to $e^{is}t_0$ and fixes the other two coordinates.
All polynomial assertions below are made separately for each $k$. The
two fields $Z_i(T)$ act by $iD_i$, where
\[
D_1=T z_1\partial_1-(T+2)z_2\partial_2+ka,\qquad
 D_2=T z_1\partial_1-(T+2)z_3\partial_3+kb.
\]
These are commuting self-adjoint operators in the Fischer inner product (orthogonal monomials of
squared norm the product of their factorials). This inner product is unitary invariant as it is
induced by the symmetric tensor power up to scale. In particular $V_j^\perp$ consists of polynomials
divisible by $t_0^{j+1}$. Each $D_i$ raises the $t_0$-degree by at most one. In this notation the operator on angular entries, after
suppressing $e^{ik\phi}$, is
\[
 G_{Z(T)}h=\tfrac12\big(D_2^2 h_{11}-2D_1D_2h_{12}+D_1^2h_{22}\big).
\]
To find a simultaneous zero eigenvalue for $D_1,D_2$, a monomial
with exponents $k n_i$ must satisfy
\[
 n_1+n_2+n_3=m,\qquad
 Tn_1-(T+2)n_2=-a,\qquad Tn_1-(T+2)n_3=-b .
\]
The coefficient matrix has determinant $(T+2)(3T+2)\ne0$.
Allowing local branches on $z_1z_2z_3\ne0$, its solution gives
\begin{equation}\label{eq:5.2}
F_T=\prod z_i^{k n_i(T)},\quad
 n_1(T)=\frac{(1+T)m}{2+3T},\quad
 n_2(T)=\frac{a+T n_1(T)}{T+2},\quad
 n_3(T)=\frac{b+T n_1(T)}{T+2}.
\end{equation}
The sum of the three $n_i(T)$ is $m$. At $T=1$ they give \eqref{eq:4.3}, all positive integers. At a
transcendental $T$ near one all three are irrational. Indeed $n_1$ is nonconstant, and the other two functions have
the form
\[
 \frac{mT^2+(3c_1+m)T+2c_1}{3T^2+8T+4},
 \qquad c_1\in\{a,b\}.
\]
Proportionality of the numerator and denominator would require
both $c_1=2m/3$ and $3c_1+m=8m/3$, which is impossible.
A nonconstant rational function over $\mathbb Q$ cannot take a
rational value at a transcendental argument. Put $F=F_1$.
This is the unique monomial of degree $km$ with both eigenvalues
zero at $T=1$.

\subsection{A polynomial solvability lemma}\label{sec:5.1}

\begin{lemma}\label{poly}
For $j=1,2$ the image of
\begin{equation}\label{eq:5.3}
V_j^3\longrightarrow V_{j+2},\qquad
        (p,q,r)\mapsto D_1^2p+D_1D_2q+D_2^2r
\end{equation}
is all of $V_{j+2}$ at a transcendental $T$, and at $T=1$ is the subspace orthogonal to $F$. More explicitly, at $T=1$ the image and its
orthogonal complement in the target are
\[
 V_{j+2}\cap F^\perp
 \quad\text{and}\quad
 \mathbb C\,\operatorname{proj}_{V_{j+2}}F ,
\]
respectively. The full monomial $F$ need not belong to $V_{j+2}$.
At $T=1$ the solutions $h\in V_2^3$ of the two equations
\eqref{eq:3.3} project onto arbitrary triples in $(\mathbb CF)^3$
under entrywise orthogonal projection to $\mathbb C F$.
\end{lemma}
\begin{proof}
Use $P\equiv Q\bmod t_0^h$ to mean that $P-Q$ is divisible
by $t_0^h$. For polynomials this is equivalent to equality of
the projections to $V_{h-1}$ by Fischer orthogonality. When using
local holomorphic functions the same notation means equality of
their first $h$ Taylor coefficients in the normal coordinate.
We use local holomorphic branches of $F_T$ near points of $t_0=0$
with all $z_i\ne0$. For a homogeneous polynomial $P_1$ of degree $km$, if $D_i P_1$ vanish modulo
$t_0^h$, $h\ge1$, then
\begin{equation}\label{eq:5.4}
P_1/F_T=c_1+O(t_0^{h+1}).
\end{equation}
In fact the two logarithmic vector fields given by the differential parts of $D_i$, together with
the Euler field, form a frame there by the same nonzero determinant
as above in the basis $z_i\partial_i$. The two derivatives of the
quotient equal $(D_i P_1)/F_T$ and its Euler derivative vanishes.
Thus all first derivatives are divisible by $t_0^h$. The normal
derivative eliminates the coefficients of $t_0^1,\ldots,t_0^h$
and the tangential derivatives make the constant coefficient
locally constant. This proves \eqref{eq:5.4}. For transcendental $T$, the constant has to be
zero. Otherwise the polynomial restricted to $t_0=0$ is locally a nonzero multiple of $F_T$. Its
logarithmic derivative restricted to an affine chart of that projective line has residues $k n_i(T)$
at the coordinate zeros in that chart, impossible for a polynomial. More explicitly, on the line $t_0=0$ in projective space,
take a chart $z_j=1$. At a zero of a different coordinate $z_i$
the logarithmic derivative of a nonzero polynomial has integer
residue equal to its order of vanishing. That of the chosen branch
of $F_T$ has residue $k n_i(T)$. The three coordinate zeros are
distinct and simple on this line since all entries of $w$ are
nonzero. The equality of logarithmic derivatives extends from
the local identity to an identity of rational differentials, giving
the contradiction.

Suppose next that $D_iD_j Q_1$ vanish modulo $t_0^h$ for all pairs. Applying \eqref{eq:5.4} to $D_j
Q_1$ gives constants $c_j$, already zero for transcendental $T$. At $T=1$ they are zero as well. To
see this, on the line $t_0=0$ the differential of $Q_1/F$ is the restriction of a logarithmic form
$\sum b_i\,dz_i/z_i$. Its coefficients are uniquely prescribed by the two values $c_1,c_2$ on the
logarithmic fields and the Euler value zero. Indeed before
restriction to tangent vectors of the line, the ambient differential
at each of its generic points is known on that three-vector frame.
Writing it in the dual logarithmic basis uses the same constant
matrix everywhere. In particular $\sum b_i=0$ and the form
descends to the projective line. In a chart $z_j=1$ the residue
at $z_i=0$ for $i\ne j$ is $b_i$. On the other hand $Q_1/F$
restricts to a rational function on this line. The differential
of a rational function has zero residue at every point, as follows
by differentiating its Laurent series. Thus all $b_i$ are zero,
and the two values $c_j$ are zero as well. Thus $D_j Q_1$ are divisible by $t_0^{h+1}$ and a
second use of \eqref{eq:5.4} gives
\begin{equation}\label{eq:5.5}
Q_1=cF+O(t_0^{h+2})\quad (T=1),\qquad
      Q_1=O(t_0^{h+2})\quad(T\text{ transcendental}).
\end{equation}
The divisibilities are polynomial identities since they hold on an open piece of the hyperplane.

If $Q_1\in V_{j+2}$ annihilates the image of \eqref{eq:5.3},
self-adjointness and commutation give $D_iD_l Q_1\perp V_j$
for every $i,l$. Thus the hypothesis above holds with $h=j+1$.
Since $Q_1$ has degree at most $j+2$ in $t_0$, \eqref{eq:5.5}
gives $Q_1=0$ for transcendental $T$ and
$Q_1=c\,\operatorname{proj}_{V_{j+2}}F$ for $T=1$. Conversely, at $T=1$ the full monomial $F$ annihilates the image
by self-adjointness, so its orthogonal projection to $V_{j+2}$
does too. The projection is nonzero since $F$ is nonzero generically
on $t_0=0$. This proves the first claim.

For the projection assertion let $\Pi_F$ be projection onto
$\mathbb CF$ and let
\[
 \mathcal L(h_{11},h_{12},h_{22})=
 (D_2h_{11}-D_1h_{12},\ D_2h_{12}-D_1h_{22})
 \ \in V_3^2,\qquad h\in V_2^3.
\]
At $T=1$ the kernel is precisely the system \eqref{eq:3.3}
for a fixed phase $k$. A linear relation on $\Pi_F^3(\ker\mathcal L)$,
with coefficients represented by $c_{11},c_{12},c_{22}$ via the
Hermitian product, places the projection of
$(c_{11}F,c_{12}F,c_{22}F)$ to $V_2^3$ in
$(\ker\mathcal L)^\perp=\operatorname{im}\mathcal L^*$.
Thus there are $U,V\in V_3$ satisfying
\[
 D_2U\equiv c_{11}F,\qquad
 -D_1U+D_2V\equiv c_{12}F,\qquad
 -D_1V\equiv c_{22}F\pmod{t_0^3}.
\]
A first-order operator $D_i$ lowers the order of divisibility by
at most one. Since $D_iF=0$, differentiating the first and third
congruences by both operators gives
\[
 D_1D_2U,\ D_2^2U,\ D_1^2V,\ D_2D_1V\equiv0\pmod{t_0^2}.
\]
Apply $D_1$ and $D_2$ to the middle congruence and use commutation.
The two remaining second derivatives $D_1^2U,D_2^2V$ vanish modulo
$t_0^2$ too. The argument preceding \eqref{eq:5.5} with $h=2$
then gives $D_iU,D_iV\equiv0\bmod t_0^3$. Since $F$ does not
vanish identically on $t_0=0$, all three coefficients $c_{ij}$
are zero. The projection is therefore onto.
\end{proof}

\subsection{Construction and detuning}\label{sec:5.2}

Let $\nu=(n_1-n_2,n_1-n_3)=(\ell-1,1)$ using the integer triple \eqref{eq:4.3}. Choose a real
symmetric matrix $H$ with determinant $-1$ and $H(\nu^\perp,\nu^\perp)=0$, where $\nu^\perp$ denotes
a perpendicular vector. For instance use the matrix with zero diagonal and both other entries one in
an orthonormal basis with first axis $\nu$.

For each $k$ use Lemma~\ref{poly} to choose a solution of \eqref{eq:3.3}
in $V_2^3$ at $T=1$ projecting to $HF$. It
continues smoothly for $T$ near one to an array with the same projection and $G_{Z(T)}h=0$. To prove
this, first impose the $G$ equation modulo the line in $V_4$ spanned by the truncation of $F$.
Together with the three projection requirements this is a surjective linear map onto its fixed
target at $T=1$ by the two parts of the lemma. The first part gives surjectivity modulo that line
and the second supplies arbitrary projections in the kernel, since
$\mathcal L h=0$ implies $G_{Z(1)}h=0$. In detail, write
$F_4=\operatorname{proj}_{V_4}F$ and
\[
 \mathcal M_T h=\big(G_{Z(T)}h\bmod\mathbb C F_4,\ \Pi_F^3 h\big)
 \in (V_4/\mathbb CF_4)\oplus(\mathbb CF)^3 .
\]
On a fixed complement of $\ker\mathcal M_1$ the map remains an
isomorphism for $T$ near one. Denote the inverse there by $R_T$.
For the original solution $h_0$, take
$h_0+R_T((0,HF)-\mathcal M_T h_0)$. It is smooth, equals $h_0$
at one and has the prescribed projection. Finally the coefficient at the monomial $F$ in the $G$
equation is zero automatically. The two eigenvalues of $D_i(T)$ there form the vector $k(T-1)\nu$,
so the coefficient is
$\tfrac12 k^2(T-1)^2 H(\nu^\perp,\nu^\perp)=0$
with $\nu^\perp=(-\nu_2,\nu_1)$. The truncation of $F$ has nonzero
inner product with $F$, which gives the full equation.

Multiply the two arrays by their phase factors, add and take the real part, calling the result
$h(T)$. At $T=1$, \eqref{eq:3.3} gives
\[
h(1)=H\,\operatorname{Re}(e^{i\phi}f_1+e^{2i\phi}f_2)
                      +\operatorname{Hess}_{Z(1)}v
\]
for a smooth real $v$, where $(\operatorname{Hess}_Z v)_{ij}=Z_iZ_jv$.
In fact, for a monomial with nonzero joint frequency
$\omega=(\omega_1,\omega_2)$ each column of its coefficient matrix
is proportional to $\omega$ by \eqref{eq:3.3}. Symmetry makes the
matrix a multiple of $\omega\omega^t$, which is the negative of
the Hessian multiplier. There are finitely many monomials, and
the zero-frequency term was prescribed. On averaging $\mathcal F$ over the full phase torus all
Hessian terms disappear. The linear cross term has zero average
since the first array is $Z(1)$-invariant, and integration by parts
on the phase torus gives
\[
 \Xi\big((Z_1^2\dot v)(Z_2^2\dot v)\big)
 =-\Xi\big((Z_1\dot v)(Z_1Z_2^2\dot v)\big)
 =\Xi\big((Z_1Z_2\dot v)^2\big).
\]
The derivative $\partial_\phi$ commutes with both fields. As $-\det H=1$, averaging the
remaining square over $\phi$ gives exactly $B_0$. This proves \eqref{eq:5.1}.

Fix a transcendental $T$ near one. For the chosen $D$ there is a real array $j\in\mathcal B_2^3$ with
\begin{equation}\label{eq:5.6}
G_{Z+\epsilon W}(h(T)+\epsilon j)=O(\epsilon^2).
\end{equation}
Indeed $[Z_j,W_i]=0$ and the coefficient of $\epsilon$ in
$G_{Z+\epsilon W}h$ is
\[
 W_1 Z_2 h_{12}+W_2 Z_1 h_{12}
   -W_1 Z_1 h_{22}-W_2 Z_2 h_{11}.
\]
For each of these terms we solve the equation before applying $W_i$.
The functions $Z_j h_{\alpha\beta}$ use $V_3$ for each phase. By
\eqref{eq:5.3} with $j=1$ one can solve for each of them as $G_Z p$ with entries of $p$ in $V_1$
including the corresponding phases. Write $W_i$ in fixed left-action
generators as in Section~\ref{sec:3.2}. They commute with the right
mark action, so applying them to $p$ preserves the band of order
one. Their coefficient functions are linear in
$\operatorname{Ad}_g A_i$. Along the mark circle the conjugating
matrix is $I-J+e^{is}J$, $J=ww^*$, whose inverse is
$I-J+e^{-is}J$. The conjugation has only frequencies $0,\pm1$.
Thus $W_i p$ has frequencies through two. Consequently $G_Z(W_i p)=W_iG_Zp$ with the
required band. Take the negative of the corresponding linear combination. No bound for this solution
as $T$ approaches one is needed.

\section{Averaging on the zero set of the group term}\label{sec:6}

The space of restrictions of genuine tensors is smaller than the space of all smooth functions on
the marks. The following fact permits a correction using only the former space.

\begin{lemma}\label{averaging}
Fix a transcendental $T$ near one. If a finite positive Borel measure $\sigma$ on $S$ satisfies
\begin{equation}\label{eq:6.1}
\int_S G_Z k\,d\sigma=0\qquad(k\in\mathcal B_2^3),
\end{equation}
then $\sigma$ is invariant under all the phases averaged by $\Xi$.
\end{lemma}
\begin{proof}
Extend $\sigma$ by zero from the closed subset $S$ to $\mathcal D$.
By varying the entries independently, \eqref{eq:6.1} gives
$\int Z_jZ_l u\,d\sigma=0$ for all $j,l\in\{1,2\}$ and all
$u\in\mathcal B_2$, including complex tests by linearity.
The support of $\sigma$ need not be a smooth manifold. We work
with smooth tests on $\mathcal D$ throughout.

\smallskip
\noindent\emph{Removing the frequency restriction locally.} On unitary frames put $c_0=u_*^*g w=\sum_i w_i b_i$. Its modulus is well defined on the quotient and is invariant
under \eqref{eq:4.1}, which multiplies $c_0$ by $e^{is}$. We first show that on $|c_0|>0$ one
may use unrestricted smooth compactly supported tests.

In a local section of \eqref{eq:4.1} write $z=e^{is}$ on its orbits. The components of the row transform as
\[
b_i(z)=b_i+(z-1)w_i c_0 .
\]
For $|c_0|>0$ the points of $S$ on that circle are among the roots of the monic cubic
\[
\prod_i(z-1+b_i/(w_i c_0)).
\]
For the nonnegative powers of any finite Fourier sum divide by this monic cubic and take the
polynomial remainder of degree at most two. For negative powers apply the conjugate construction to
$\bar z$. The resulting sum agrees on $S$ and has frequencies through two. Its coefficients are
smooth even at repeated roots, because monic division uses no division by differences of roots. Use
a partition of unity on the orbit space over the compact support, with an invariant cutoff away from
$c_0=0$. This constructs a global band-two function agreeing on $S$ with the Fourier sum. Indeed $b_i/c_0$ is unchanged by the scalar ambiguity of
a local section. Repeated roots and roots off the unit circle
require no choices. If two smooth functions agree on $S$, the
derivatives $Z_jZ_l$ also agree there, since for each point of $S$
the entire two-parameter $Z$ orbit stays in $S$. This argument
applies also at intersections of the $S_i$. Smooth functions
supported away from $c_0=0$ are approximated in $C^2$ by their Fourier sums for \eqref{eq:4.1}, with
support still away from $c_0=0$. This proves the local assertion.

\smallskip
\noindent\emph{The exceptional locus.}
In fact $\sigma$ gives no mass to $c_0=0$. Use the band-zero test
\[
|c_0|^2\,\chi(|c_0|^2/\delta^2),
\]
with a smooth cutoff one near zero and zero above one. The second derivatives by $Z_j$ are bounded
independently of $\delta$, since the first derivatives of $|c_0|^2$ are $O(|c_0|)$. At zero the sum
of the second derivatives is $2\sum_j |Z_j c_0|^2>0$. Here take derivatives in the lifted
coordinates of \eqref{eq:4.2}. Otherwise the three numbers $w_i b_i$ would pair to zero with the
three independent rows $(1,1,1),(T,-T-2,0),(T,0,-T-2)$, which is impossible. Dominated convergence
with \eqref{eq:6.1} proves the assertion.

\smallskip
\noindent\emph{Two phase invariances on each piece.}
Decompose $\sigma$ by the first index $i$ with $b_i=0$, that is,
$\sigma_i=\sigma|_{S_i\setminus\bigcup_{r<i}S_r}$. This is a
positive measure supported on $S_i$, even if the supports overlap. On
$|c_0|>0$ each separately annihilates $Z_jZ_l$ on arbitrary compactly supported tests. Indeed
multiply a test by
\[
 \chi(|b_i|^2/\delta^2)\prod_{r<i}\big(1-\chi(|b_r|^2/\delta^2)\big)
\]
with $0\le\chi\le1$ as before. Both $Z$ fields kill these factors,
so dominated convergence applies to the differentiated test. On the quotient
\[
T_i=R_i-n_i(T)\Phi
\]
lies in the real span of $Z_1,Z_2$. Indeed $\sum_i T_i=0$ by the scalar identification and
\eqref{eq:5.2} gives $Z_1=TT_1-(T+2)T_2$,
$Z_2=TT_1-(T+2)T_3$. Eliminating $T_3$ gives a two-by-two
system of determinant $(T+2)(3T+2)$. The field $T_i$ preserves $|c_0|$ along $S_i$ because
$b_i=0$ there. For any smooth test $u$ apply the local result to
$u(1-\chi(|c_0|^2/\delta^2))$. In its second derivative along $T_i$ all derivatives of the cutoff vanish on
$S_i$. Since the excluded set has measure zero, this gives $T_i^2\sigma_i=0$ globally in
distributions. The integral of a test along the $T_i$ flow is bounded and has zero second derivative
in time, hence is constant. Irrationality of $n_i(T)$ and continuity under the torus action give
separate invariance under $R_i$ and $\Phi$. Indeed
$t\mapsto(t,-n_i(T)t)\bmod 2\pi$ is dense in the two-torus.
Integrals against a finite measure of the translates of a smooth
test are continuous on that torus.

\smallskip
\noindent\emph{Vanishing of the residual distributions.}
Fix $j,l$ and define the distribution of order at most two by
$\Lambda_i(u)=\int Z_jZ_l u\,d\sigma_i$. This is invariant under
$R_i$ and $\Phi$ by commutation, and the local test argument
shows that its support is contained in
\[
E_i=S_i\cap\{c_0=0\}.
\]
The $E_i$ are disjoint, since two zero components together with $c_0=0$ would force all three
components to vanish. Each is invariant under \eqref{eq:4.1}, because when $c_0=0$
the entire row $(b_i)$ is unchanged along that circle.
Choose a smooth cutoff equal to one on a neighborhood of $E_i$
and zero near the other $E_r$, and average it over the mark
circle. The resulting cutoff still has these properties by
compactness. Its product with a band-two test is still band two.
Testing $\sum_r\Lambda_r$ against this product proves
$\Lambda_i(u)=0$ for every $u\in\mathcal B_2$.

We prove that these restrictions detect the whole distribution.
First average a test in $\phi$, which does not change its pairing
with $\Lambda_i$. The remaining tests are precisely functions on
$\mathrm U(3)$ invariant under scalar multiplication. Consider the
right action of the group $\mathrm U(2)$ on
$\operatorname{span}_{\mathbb C}\{e_i,w\}$, extended as the identity
on the orthogonal complement. It contains the two circles generated
by $R_i$ and by the mark motion \eqref{eq:4.1}. The action preserves
scalar-invariant functions.

It suffices to work on finite-dimensional unitary modules for this
action. Indeed polynomials in the entries of $g,\bar g$ of bounded
degree form a finite-dimensional invariant space, also after
averaging over scalar matrices. Such polynomials are dense in the
scalar-invariant $C^2$ topology on smooth tests. For example, extend
a test smoothly to a compactly supported function on the ambient
real matrix space by tubular projection and a cutoff. Convolution
with a Gaussian of width tending to zero converges in $C^2$.
For fixed width the convolution extends to an entire function of
the complexified real coordinates, by the Gaussian integral over
compact support. Its Taylor polynomials converge with derivatives on
compact sets. Restrict and average over scalar matrices. Finally,
averaging a Hermitian product over the compact group and taking
orthogonal complements decomposes each of these finite spaces into
irreducible subspaces.

On such an irreducible subspace represent the functional by a vector
$\xi$ using the invariant Hermitian product. Invariance makes $\xi$
a weight-zero vector for $R_i$. Annihilation of the allowed tests
makes its components of weights $-2,-1,0,1,2$ for the mark circle
zero. We spell out why these two facts force $\xi=0$.

Choose coordinates in the two-plane with first unit vector $w$.
In the complexified derived representation let $H_1,H_2,X_+,X_-$
denote the operators corresponding to the matrix units
$E_{11},E_{22},E_{12},E_{21}$. The diagonal torus has integral
weights, $H_1,H_2$ are self-adjoint and $X_+^*=X_-$. Starting with
a joint unit weight vector $v$ of maximal first weight $p$, we
have $X_+v=0$. If $(H_1-H_2)v=dv$, then
\[
 H_1X_-^jv=(p-j)X_-^jv,\qquad
 X_+X_-^jv=j(d-j+1)X_-^{j-1}v\quad(j\ge1)
\]
by the matrix unit commutators. The nonzero vectors in this string
span an invariant space, hence the whole irreducible module since
$\mathrm U(2)$ is connected. The weights for the first coordinate
are consecutive and simple, and the two off-diagonal operators
connect every adjacent pair with nonzero coefficients by adjointness.

The infinitesimal generator of $R_i$ is represented by $i e_i e_i^*$
on the two-plane. Both its off-diagonal entries in the chosen
coordinates are nonzero since $|\langle w,e_i\rangle|^2=1/3$.
Its action in the weight basis just described is therefore
tridiagonal with nonzero adjacent diagonals. If $\xi\ne0$, zero
must occur among the mark weights since the two circles are
conjugate. The components of $\xi$ at this weight and its neighbors
are zero. Applying the tridiagonal equation $R_i\xi=0$ successively
in both directions forces every component to vanish, including when
zero is an endpoint weight. This contradiction proves that the
functional is zero on each irreducible subspace. By $C^2$ density
$\Lambda_i=0$.

In particular $\int Z_j^2u\,d\sigma_i=0$ for both $j$ and all
smooth $u$. The bounded affine function argument gives invariance
under both $Z$ fields. Together with $\Phi$-invariance this gives
invariance under each column phase. Indeed the rows of
\eqref{eq:4.2} in the three $R_i$ directions and the row $(1,1,1)$
have determinant $(T+2)(3T+2)\ne0$, and
$R_1+R_2+R_3=m\Phi$ on the quotient. Summing proves the lemma.
\end{proof}

\begin{corollary}\label{separation}
If a continuous real $F_*$ on the marked family has $\Xi F_*>0$ on $S$, there is a smooth real $k\in\mathcal B_2^3$ with
\begin{equation}\label{eq:6.2}
F_*+G_Z k>0\quad\text{on }S .
\end{equation}
\end{corollary}
\begin{proof}
Put $\mathcal A=\{(G_Z k)|_S:k\in\mathcal B_2^3,\ k\ \text{real}\}$.
If $F_*|_S+\mathcal A$ misses the open convex cone of strictly
positive functions in $C(S;\mathbb R)$, Hahn--Banach separation
gives a nonzero continuous linear functional $\Lambda$ such that
$\Lambda(F_*|_S+a)\le\Lambda(v)$ for all $a\in\mathcal A$ and $v>0$.
Allowing arbitrary multiples of $a$ shows $\Lambda(\mathcal A)=0$.
Scaling $v$ by arbitrary positive constants gives
$\Lambda(F_*|_S)\le0$ and $\Lambda(v)\ge0$. Approximation by
$v+\delta$ extends nonnegativity to $v\ge0$. The Riesz representation
theorem gives a nonzero positive measure $\sigma$ satisfying
\eqref{eq:6.1}. The lemma and phase invariance of $S$ imply
\[
 0\ge\int_S F_*\,d\sigma=\int_S\Xi F_*\,d\sigma>0 ,
\]
a contradiction. The argument does not require the range
$\mathcal A$ to be closed.
\end{proof}

\section{The common family}\label{sec:7}

The next construction is made at $D_0$ and $T=1$ prior to fixing $\tau$. Strict estimates will then
persist for $D$ close to $D_0$ and $T$ close to one.

The distinct-family perturbations preserve the common flats.
To remove those flats we will first construct a Codazzi array
$h^C$ and then a correction $k^C$. Both must come from genuine
tensors, including at the points where many common marks yield the
same pair of projective points.

Use a unitary frame $(p,x,w')$, set $A=xp^*-px^*$ and put
\[
q=\cos\vartheta\,p+\sin\vartheta\,x,\qquad y=Aq,\qquad
       \text{fiber point }e^{i\phi}p^a q^b .
\]
We ignore the phase of $w'$. The identifications are common phase $z$ of $p,x$ accompanied by
$\phi\mapsto\phi-m\arg z$, the shift $\vartheta\mapsto\vartheta+\pi$ accompanied by
$\phi\mapsto\phi-b\pi$, and reversal $(x,\vartheta)\mapsto(-x,-\vartheta)$. The latter reverses both
angular columns. These account for the choices of representative, position on a projective geodesic,
and orientation. We compute with both signs of the mark retained.
Under reversal the angular fields change sign, so their second-order
operator and the symmetric entries descend to the quotient. In
particular, $\vartheta$ in this section is a real angular parameter.

Use the angular basis $U+V,-U+V$. If $Z_0$ rotates $p,x$ by $p'=x,\ x'=-p$ keeping $\phi,\vartheta$
fixed, the actual projecting fields are
\begin{equation}\label{eq:7.1}
\begin{gathered}
\mathcal X_1=Z+\epsilon W_D,\qquad
 \mathcal X_2=Y,\qquad W_D g=2(DA)g,\\
 Z=(1+2T)Z_0,\qquad Y=-Z_0+2\partial_\vartheta.
\end{gathered}
\end{equation}
In the formula for $W_D$, the variable $g$ denotes the unitary frame, with $\phi,\vartheta$ fixed. The
first source motion rotates both representatives forward at unit
speed. The second rotates $p$ backward and $q$ forward at unit
speed, hence has relative angular speed two. Both motions use
horizontal Hopf representatives and leave $\phi$ constant.
Their total moments are $2A,0$, respectively, which gives
\eqref{eq:7.1}. The three fields $Z,Y,W_D$ commute, because $Z_0$
is equivariant for the left action, fixes $A$ and does not change
$\vartheta$, while $W_D$ is independent of $\vartheta$. Write $\mathcal P$
for the $Z_0$ circle average and $W=W_{D_0}$. Except when the
parameter is displayed explicitly we take $T=1$ in the following
construction.

\subsection{Extending angular entries}\label{sec:7.1}

The endpoints of the arcs are $\vartheta\in(\pi/2)\mathbb Z$.
On $0<c<1$ the common source plane is a smooth section with the
two unit split directions determined up to simultaneous sign.
For an array $h$ in the basis $U+V,-U+V$, the
matrix in the split source basis $U,V$ is
\[
 (M^{-1})^t h M^{-1},\qquad M=\begin{pmatrix}1&-1\\1&1\end{pmatrix}.
\]
Prescribe this matrix on the two partial gradient lines and
precompose in each argument with orthogonal projection to those
lines in the source metric. Simultaneous reversal of $U,V$ does
not change the resulting bilinear form. Each distinct split column
over $c=1/4$ is orthogonal to the corresponding gradient by the
proof of Lemma~\ref{distinct-extension}. Thus the source form
annihilates those columns, and \eqref{eq:2.2} makes the actual
tensor annihilate their $C_E$ images for every $E$.

At the endpoints the gradients vanish. We give an extension
criterion there. In the following lemma the physical endpoint
bundle is the restriction of $X$ to the diagonal $\{c=1\}$ or to
the orthogonality locus $\{c=0\}$ in $B$. Fix one endpoint
$\vartheta_*$ and write
\[
 s=(\vartheta-\vartheta_*)/2,\qquad
 g(s)=\exp(-sA)g_*,\qquad \phi(s)=\phi_* .
\]
Then $Y=\partial_s$ with the endpoint data fixed. The representatives
are $p(s)=e^{-sA}p_*$ and $q(s)=e^{sA}q_*$, since
$q(s)=e^{(\vartheta_*+2s)A}p(s)$. Here the subscript $*$ refers to
the current endpoint. We have
$x(s)=Ap(s)$ and $y(s)=Aq(s)$.

\begin{lemma}\label{endextension}
At coincidence the marks at a fixed point of the physical endpoint
bundle, with signs retained, form a real unit three-sphere, and at orthogonality a unit
circle. In either case let $\omega$ be the unit mark in the
corresponding real vector space. A term $s^j P_{j+2}(\omega)$ in
any one of the three angular entries extends to a smooth tensor
as in \eqref{eq:2.2} if $j\ge0$ is an integer and $P_{j+2}$ is a
real homogeneous polynomial of degree $j+2$ with smooth coefficients
on the physical endpoint bundle. One may also use lower degrees of
the same parity.
\end{lemma}
\begin{proof}
At coincidence take $\vartheta_*=0$ using the shift identification,
and choose a local unit $p_*=q_*$. The mark is a unit vector
$\omega=x_*\in p_*^\perp\simeq\mathbb R^4$ and the two split
directions in fixed representatives are $\omega,\omega$. Their
signed pair $(-\omega,\omega)$ is normal to the diagonal.
At orthogonality take $\vartheta_*=\pi/2$ and choose local unit
representatives $p_*,q_0$ of the two lines. Then
$x_*=q_*=\omega q_0$ with $\omega\in S^1\subset\mathbb C$,
and $y_*=-p_*$. Expressed at the fixed representatives $p_*,q_0$
the split directions are $\omega q_0,-\bar\omega p_*$. In either
description the fiber point determines the remaining phase. In
the orthogonal case, if that point is
$e^{i\phi_0}p_*^a q_0^b$, then $e^{i\phi_*}=e^{i\phi_0}\omega^{-b}$. The
orthogonality locus has tangent equation
$v^*q_0+p_*^*z=0$, so its real normal plane consists of
$(-\omega q_0,-\bar\omega p_*)$ for arbitrary complex $\omega$.

At coincidence the change $(s,\omega)\mapsto(-s,-\omega)$
is exactly the reversal of the mark. At orthogonality it combines
reversal and the shift by $\pi$. In that case it sends $q(s)$
to $-q(s)$ and $\phi_*$ to $\phi_*-b\pi$, so the two factors
$(-1)^b$ cancel in the tensor point. Both split tangents reverse
in fixed representatives. Hence $s^j P_{j+2}(\omega)$ has the
correct parity under both identifications.

In both cases denote the two real linear injections giving the
split directions by $J_1,J_2$, and the normal isomorphism by
$J\omega=(-J_1\omega,J_2\omega)$. The tube coordinate in the base
is precisely $\nu=sJ\omega$, because the curves just displayed
are product geodesics with this initial displacement. The physical
point of $X$ is recovered by the horizontal lift of this normal
geodesic from the endpoint using the tensor Hopf connection.
This identifies the tube in $X$ smoothly with the pullback of
the normal tube to the physical endpoint bundle. The angular
vectors along it are the parallel translates of the split
directions, since in each factor they are the velocity of that
geodesic up to sign.

Polarize $P_{j+2}$ to a symmetric $(j+2)$-linear form $P^\sharp$.
For a desired entry of the split block $(i,l)$, parallel transport
the two input vectors back to the endpoint, calling the results
$v_i,v_l$. Choose smooth left inverses $J_i^\dagger,J_l^\dagger$
on their respective ambient spaces by orthogonal projection. Use
the expression
\[
 P^\sharp\big((J^{-1}\nu)^{[j]},J_i^\dagger v_i,J_l^\dagger v_l\big)
\]
where $[j]$ indicates $j$ repeated slots. This is smooth even at
$\nu=0$ and has the prescribed value on the angular pair. For a
mixed block use its transpose in the opposite block. The two
pure blocks and the mixed block can be prescribed independently.
Lower degrees are made homogeneous by multiplying by the appropriate
power of $|\omega|^2$. Local constructions patch by a partition
of unity on the physical tube.
\end{proof}

The velocity of the $Z$ motion projects at an endpoint to the
horizontal lift of $(1+2T)(J_1\omega,J_2\omega)$ for the tensor
Hopf connection. Consequently $Z$ applied to a scalar on the
physical endpoint bundle is linear in $\omega$ there. When gluing
the endpoint extensions to regular ones, we take both endpoint
tubes disjoint from a neighborhood of $c=1/4$, so the vanishing
on the distinct columns remains exact.

\subsection{Functions with prescribed averages}\label{sec:7.2}

Use the integer $k=4$, $d=km$, $h_*=d/2$. For an arbitrary symmetric complex $d$-linear form $F$ on $\mathbb C^3$ define
\begin{equation}\label{eq:7.2}
f_F=e^{ik\phi}F((p+ix)^{h_*},(p-ix)^{h_*}).
\end{equation}
Repeated arguments in $F$ are denoted by powers. Under $Z_0$
the two vectors $p+ix,p-ix$ have opposite weights $-1,1$.
Under common scalar multiplication of the frame the two groups
of arguments supply the factor $z^{2h_*}=z^{km}$, cancelled
by the phase. The shift of $\vartheta$ changes the phase factor by
$e^{-ikb\pi}=1$, and reversal merely interchanges the two vectors.
Thus \eqref{eq:7.2} is invariant under $Z,Y$ and the identifications. Write $\mathcal S$ for the real vector space of their real parts. Each is the
$\mathcal P$-average at \emph{both} endpoint types of a smooth function on the physical endpoint
bundle, independent of the mark. At coincidence use a constant multiple of $e^{ik\phi}F(p^d)$, and
at orthogonality of $e^{ik\phi}F(p^{ka},x^{kb})$. At coincidence $q=p$ and the first expression descends because
$d=k(a+b)$. At orthogonality $q=x$ and changing the phases of
$p,x$ independently by $e^{it_1},e^{it_2}$ requires the change
$\phi\mapsto\phi-a t_1-b t_2$ to keep the physical tensor fixed.
This cancels the phase of $F(p^{ka},x^{kb})$. Thus both
expressions are scalars on their physical endpoint bundles. To verify the averages, express $p,x$
by $p+ix,p-ix$. The circle retains exactly equal multiplicities of the two eigenvectors, so each
average is a scalar multiple of \eqref{eq:7.2}. To check that the constants are nonzero, take a pure
power of a linear form taking values $1,0$ at $p,x$. The integrals are the averages of $\cos^d t$
and $\cos^{ka}t\sin^{kb}t$, respectively, strictly positive by evenness. Divide by these constants
and take real parts.

For the dimension argument below, omit the variable $\vartheta$ and
retain the ordered pair of nonzero eigenlines. The space of
orthonormal pairs $(p,x)$ has dimension $8$. Adjoining the circle
of $\phi$ and dividing by the common phase and the $Z_0$ rotations
gives a compact smooth manifold $\mathcal M$ of dimension $7$.
Indeed a stabilizing pair of phases must satisfy
$ze^{it}=ze^{-it}=1$ and $z^m=1$. The resulting finite kernel is
independent of the point, and the effective torus acts freely.
Equivalently one has local coordinates consisting of the ordered
eigenlines and a circle coordinate. We work before the remaining
finite identifications. Since $W$ commutes with the two actions
and is independent of $\vartheta$, it defines a complete vector field
on $\mathcal M$.

\subsection{Motion of the mark and the exceptional points}\label{sec:7.3}

Along $W$ we have $A'=2[D_0 A,A]$. The left motion belongs to $\mathrm{SU}(u_*^\perp)$ fixing $u_*$.
Let $\mathcal E$ be the union of the following sets of moments.

\begin{itemize}
\item $PA=0$.
\item $\ker A=\mathbb C u_*$ and $A$ is one of the three unit eigenaxes of $D_0|_{\mathfrak h}$, with either sign.
\end{itemize}

If $PA=0$, in the decomposition $\mathbb C u_*\oplus u_*^\perp$
the Hermitian matrix $-iA$ has the form
\[
 \begin{pmatrix}-2\alpha&v^*\\ v&\alpha I_2\end{pmatrix}.
\]
A vector perpendicular to $v$ in $u_*^\perp$ is an eigenvector,
so $\alpha\in\{0,1,-1\}$. Since the operator norm is one we must
have $|-2\alpha|\le1$, hence $\alpha=0$. Now $|v|=1$ and the two
nonzero eigenspaces are spanned by $(u_*\pm v)/\sqrt2$. Their span
is the complex plane of $p,x$. Here $D_0A=0$, so $W=0$.

If $PA\ne0$ and $[D_0A,A]=0$, then $D_0 A$ has simple spectrum $i\beta,-i\beta,0$ with $\beta\ne0$
and kernel $\mathbb C u_*$. Thus $u_*$ is an eigenline of $A$. If it is the kernel, $A\in\mathfrak
h$ and it is an eigenaxis as above. Otherwise $PA$ is nonzero and both $PA,D_0A$ are traceless
diagonals on the two complementary eigenlines. Thus they are
proportional, making $PA$ an eigenvector of $D_0|_{\mathfrak h}$.
Its three distinct eigenvalues leave only finitely many such
ordered frames of lines. Along a stationary moment the frame
motion is $\exp(2tD_0A)$. In the present case one nonzero
eigenline of $A$ is $\mathbb Cu_*$, where the motion is trivial,
and the other has speed $\pm 2\beta$. Hence \eqref{eq:7.2}
acquires the factor $e^{\pm 2i h_*\beta t}$. Its real part cannot
have phase derivative identically zero on that trajectory unless
its complex amplitude vanishes.
For generic $F$ its amplitude is nonzero at all of these finitely many frames, because a linear form
nonzero on both eigenlines supplies a nonzero evaluation.

\begin{lemma}\label{critical-trajectories}
For a dense set of $f\in\mathcal S$, every complete $W$ trajectory
on which $\dot f$ vanishes identically has $A\in\mathcal E$.
\end{lemma}
\begin{proof}
The preceding stationary cases outside $\mathcal E$ exclude
only finitely many proper linear subspaces of $\mathcal S$.
For the remaining case consider a nonstationary moment. At a nonstationary moment at least
one nonzero eigenline moves, since the two lines determine $A$. Denote the corresponding eigenvector
along the motion by $v(t)$ and the other by $v'(t)$, where the prime in this paragraph is a label.
As polynomials on linear forms $\xi$, the seven derivatives of orders zero through six at time zero
of
\[
e^{ik\phi(t)}\big(\xi(v(t))\xi(v'(t))\big)^{h_*}
\]
are complex linearly independent. In order $j$, the multiplicity of the factor $\xi(v(0))$ is
exactly $h_*-j$. Indeed differentiating $j$ distinct factors from the moving vector gives the unique
contribution of that lowest multiplicity, nonzero since its derivative is not proportional to the
vector and the other eigenline is distinct. We have $h_*\ge6$. Testing \eqref{eq:7.2} on powers of
arbitrary linear forms proves independence on the space of $F$. Phase differentiation just
multiplies by $ik$. More explicitly, a relation among the seven complex linear
functionals of $F$ would be an identity on every pure power.
In a nontrivial relation the term of largest derivative order
would be the only term with its lowest multiplicity, a contradiction.
Thus the complex evaluation map is onto $\mathbb C^7$.
Multiplication by $ik$ and taking real parts give surjectivity of
\[
 \mathcal S\longrightarrow\mathbb R^7,\qquad
 f\longmapsto(W^j\dot f)_{j=0}^6
\]
at every point with nonstationary moment.

A nonstationary moment cannot become stationary at finite time
by uniqueness for the autonomous equation $A'=2[D_0A,A]$.
Take a countable cover of this open subset of $\mathcal M$ by
flow boxes for $W$, with six-dimensional transversals $D_*$. On
$D_*\times\mathcal S$ the preceding evaluation is a submersion
by its derivative in the second variable. Its zero set thus has
dimension $\dim\mathcal S-1$. The projection to $\mathcal S$ has
measure zero by Sard's theorem. The countable union of these
exceptional sets and the finite union for stationary moments still
have measure zero. A complete orbit on which $\dot f=0$ would
meet a transversal in its flow box and give all seven zero values.
This proves the lemma.
\end{proof}

\subsection{A second phase and a positive average}\label{sec:7.4}

We need particular functions $f,g_1\in\mathcal S$ and a smooth $m_0$ invariant under $Z,Y,W$ and the identifications, with
\begin{equation}\label{eq:7.3}
-\dot g_1\dot m_0>0
               \quad\text{on }\{A\in\mathcal E,\ \dot f=0\}.
\end{equation}
Define
\[
\begin{aligned}
  U_0&=e^{ik\phi}\big(u_*^*(p+ix)\,u_*^*(p-ix)\big)^{h_*},\\
  U_1&=e^{ik\phi}\det(u_*,p,x)^{h_*}.
 \end{aligned}
\]
Here the determinant uses the three columns in the specified order. Both are $W$-invariant because
this motion fixes $u_*$ and has determinant one. They are invariant under $Z,Y$ and the
identifications, using even $h_*$. On $PA=0$ the first is nonzero with constant modulus and the
second vanishes. On the three axes in $\mathfrak h$ the roles are reversed.

There exists a function $U_2$ of type \eqref{eq:7.2} taking the same values as $U_1$ on the three
axes, for every choice of representatives and phase. To see this choose orthonormal coordinates in
$u_*^\perp$ identifying the three orthogonal axes in $\mathfrak{su}(2)$ with the usual diagonal and
two off-diagonal Pauli axes. Such coordinates exist by the adjoint action of $\mathrm{SU}(2)$ on
orthonormal oriented frames in its Lie algebra, allowing signs. Testing the three evaluations on a
pure power of a linear form with coordinates $(z_1,z_2)$ yields nonzero multiples of
\[
(z_1z_2)^{h_*},\qquad (z_1^2-z_2^2)^{h_*},
                 \qquad (z_1^2+z_2^2)^{h_*}.
\]
They are independent by the coefficients at $z_1^{2h_*}$ and $z_1^{2h_*-2}z_2^2$ and then the middle
monomial, as $h_*>2$. Thus one can prescribe the three complex values. They transform the same way
as $U_1$ under change of the two phases, and reversal causes no change.

Fix a sufficiently small $\alpha>0$ and set
\[
m_0=-\operatorname{Re}(U_0+\alpha U_1),\qquad
       g_1=\operatorname{Re}(U_0+\alpha U_2).
\]
For $f=\operatorname{Im}(U_0+\alpha U_2)$, \eqref{eq:7.3} follows directly on the three axes and by
uniform continuity on $PA=0$ starting at $\alpha=0$ there. For clarity put $V_2=U_0+\alpha U_2$ and $V_1=U_0+\alpha U_1$.
For this preliminary choice of $f$ one has
\[
 \dot f=k\operatorname{Re}V_2,\qquad
 -\dot g_1\dot m_0=k^2\operatorname{Im}V_2\,\operatorname{Im}V_1.
\]
On the axes $V_2=V_1=\alpha U_1$ has modulus $\alpha$.
On $PA=0$ we have $V_1=U_0$ of modulus one and may require
$|V_2-V_1|<1/4$ uniformly. If $\operatorname{Re}V_2=0$ there,
the imaginary parts have the same strict sign. By
compactness \eqref{eq:7.3} persists for a sufficiently close $f$ from Lemma~\ref{critical-trajectories}.
Indeed on the compact subset of $\mathcal E$ with
$-\dot g_1\dot m_0\le0$, lifted to $\mathcal M$, the preliminary
$|\dot f|$ has a positive minimum if the subset is nonempty. Only $f,g_1$ need the endpoint lifting property. The function $m_0$ will be
multiplied by a cutoff away from the endpoints.

Write $b_0=\dot f^2,\ b_1=-\dot g_1\dot m_0$. With $\Phi_t^W$ the $W$ flow, choose $S_0>0,\beta>0$ such that
\begin{equation}\label{eq:7.4}
\overline b_0+\beta b_1>0,\qquad
 \overline b_0=\int_{-S_0}^{S_0}
       \frac{S_0-|t|}{S_0^2}\, b_0\circ\Phi_t^W\,dt .
\end{equation}
On a neighborhood of the compact exceptional zero set in \eqref{eq:7.3}, $b_1$ is positive. On its compact complement each trajectory sees a positive value
of $b_0$, by Lemma~\ref{critical-trajectories} or already at time
zero on $\mathcal E$. For each such point, positivity at a fixed
time persists in a neighborhood. By a finite subcover we can
choose $S_0$ larger than the absolute values of all those times.
Continuity in time and positivity of the weight on the open
interval make $\overline b_0$ positive on the compact complement.
It has a positive minimum there, so adding $\beta b_1$ for small
$\beta>0$ preserves positivity. On the first neighborhood
$\overline b_0\ge0$ and $b_1>0$ suffice. Define
\[
m_1=-\int_{-S_0}^{S_0}\frac{S_0-|t|}{S_0^2}
                \int_0^t(t-v)b_0\circ\Phi_v^W\,dv\,dt .
\]
For positive or negative $t$, integration by parts gives
\[
 W^2\int_0^t(t-v)b_0\circ\Phi_v^W\,dv
 =b_0\circ\Phi_t^W-b_0-tWb_0 .
\]
The outer weight is even with integral one, so
$-W^2m_1=\overline b_0-b_0$. The function $m_1$ is invariant under $Z,Y$ by commutation and
the corresponding invariance of $b_0$. Reversal conjugates the
$W$ flow at time $t$ to that at $-t$, so the even outer weight
gives reversal invariance as well. The phase and shift
identifications commute with the flow.

\subsection{The two common arrays}\label{sec:7.5}

We first modify the angular entries by the Hessian of a
function $v$. This preserves the Codazzi identities and allows us to
prescribe smooth entries at both ends of each arc. We then correct
the curvature by a second array. The position average of this
correction requires a second derivative in the $Y$ direction, so
we will match both the mean and the first moment on each arc.

Choose a smooth nonnegative function $\zeta(\vartheta)$ of period $\pi/2$, symmetric about the midpoint
of each arc and supported away from its endpoints. Normalize its mean to one on each arc. The length
in $Y$ time is $l_0=\pi/4$. For a small constant $\kappa>0$ put $m_C=(\beta/\kappa)m_0+m_1$ and set
\begin{equation}\label{eq:7.5}
h^C_{11}=\kappa g_1+Z^2 v,\qquad
 h^C_{12}=f+ZY v,\qquad
 h^C_{22}=\zeta m_C+Y^2v,\qquad \mathcal P v=0 .
\end{equation}
These entries satisfy \eqref{eq:3.3} for $(Z,Y)$ since $Z$ kills $\zeta$ and $f,g_1,m_C$ are invariant under both fields.

At each endpoint choose smooth scalars $\varphi,\psi$ as in Section~\ref{sec:7.2}, with $\mathcal
P\varphi=f,\ \mathcal P\psi=g_1$. In the coordinates of Section~\ref{sec:7.1} define $v=v_0+s v_1$
near that endpoint by
\[
Z^2v_0=\kappa(\psi-g_1),\qquad Zv_1=\varphi-f,
             \qquad\mathcal P v_i=0.
\]
To see periodic solvability explicitly, for $\mathcal P u=0$ put
\[
 \mathcal I u=\frac1{2\pi}\int_0^{2\pi}(t-\pi)\,u\circ\Phi_t^{Z_0}\,dt .
\]
Integration by parts gives $Z_0\mathcal Iu=u$ and $\mathcal P\mathcal Iu=0$.
Hence we can take $v_0=\kappa(1+2T)^{-2}\mathcal I^2(\psi-g_1)$
and $v_1=(1+2T)^{-1}\mathcal I(\varphi-f)$ on the endpoint data.
These unique zero-mean solutions are smooth also in $T$. Since $[Y,Z_0]=0$, the coordinate change along $Y$ identifies
$\mathcal P$ with the same average on endpoint data. Thus the
function $v_0+s v_1$ still has zero mean at each $s$.
Use smooth even cutoffs in $s$ equal to one near the endpoints,
with disjoint supports in the tubes where $\zeta=0$, and extend
by zero into the interiors. The reversal at the
second endpoint includes the shift by $\pi$. The endpoint scalars are even in the marked direction,
$Z$ reverses sign, and $v_0,v_1$ have the respective even and odd parities. Equivalently average
these choices over the finite identifications after the phase quotient. Near an endpoint the three
entries reduce exactly to
\[
(\kappa\psi+sZ\varphi,\ \varphi,\ 0).
\]
Indeed $Yv=v_1$, $Y^2v=0$ and $Z^2v_1=Z\varphi$ in these
coordinates since $Zf=0$. These three entries extend by
Lemma~\ref{endextension}. For $j=0$ the two physical scalars are
of degree zero in the mark, and for $j=1$ the coefficient $Z\varphi$
is linear. The coordinate $s$ here varies at fixed endpoint data.
The extension is smooth in $T$ and independent of $\tau$.

We next construct a smooth extendible array $k^C$ such that, at $T=1,D=D_0$,
\begin{equation}\label{eq:7.6}
\mathcal F(h^C)-W^2 h^C_{22}+G_{Z,Y} k^C>0 .
\end{equation}
Denote the first two terms by $B_C$. Since the phase derivative commutes with the fields, expansion
and integration by parts in $Z$ give
\begin{equation}\label{eq:7.7}
\mathcal P B_C=b_0-\kappa\zeta\dot g_1\dot m_C
                   -\zeta W^2m_C+\tfrac12 Y^2 A_C,\qquad
 A_C=\mathcal P\big[(Z\dot v)^2\big] .
\end{equation}
Indeed the means of the terms linear in derivatives of $v$
are zero because $\mathcal P v=0$ and $\mathcal P$ commutes
with $Z,Y,W,\partial_\phi$. In particular
$\mathcal P W^2h^C_{22}=\zeta W^2m_C$. With $u=\dot v$,
integration by parts on the position circle gives
\[
 \mathcal P\big((ZYu)^2-(Z^2u)(Y^2u)\big)
 =\mathcal P\big((YZu)^2+(Zu)Y^2(Zu)\big)
 =\tfrac12Y^2\mathcal P\big[(Zu)^2\big].
\]
At the endpoints $A_C=O(\kappa^2)$ and $Y A_C=O(\kappa)$ from the prescribed primitives. Thus
integrating the final term in \eqref{eq:7.7} against $1$ and $s-l_0/2$ over each arc gives
$O(\kappa)$ by parts. More explicitly, $Z\dot v_0=O(\kappa)$
and $ZY\dot v=\dot\varphi-\dot f=O(1)$ at each end. For either
affine weight $a_*(s)$ the integral of $a_* Y^2 A_C$ equals
$[a_*Y A_C-a_*'A_C]_{0}^{l_0}$. Here $s\in[0,l_0]$ measures $Y$
time from the first endpoint of the arc, and the bounds hold
uniformly on the compact endpoint data. Using $Wm_0=0$ and the normalization and symmetry of $\zeta$, we obtain
\[
\frac1{l_0}\int_0^{l_0}\mathcal P B_C\,ds
    =\overline b_0+\beta b_1+O(\kappa),\qquad
 \int_0^{l_0}(s-l_0/2)\mathcal P B_C\,ds=O(\kappa).
\]
In fact $b_0$ and $b_1$ are constant along each $Y$ segment and
\[
 -\kappa\dot g_1\dot m_C-W^2m_C
 =\beta b_1-\kappa\dot g_1\dot m_1+\overline b_0-b_0
\]
is also constant along it. This explains both the mean and the
cancellation of its centered moment. The estimates are uniform,
with $m_1$ already fixed. By \eqref{eq:7.4} the first expression has a
strictly positive uniform lower bound for small $\kappa$.

Choose a small positive constant $b_*$ below half this lower bound. On each arc use the target function
\[
P_C=b_*+\big(a_0+a_1(s-l_0/2)\big)\zeta .
\]
Both coefficients are functions of the initial data of the
$Y$ segment, kept constant along it. Here $a_0$ is the preceding
mean minus $b_*$ and $a_1$ is the centered moment above divided by
$\int_0^{l_0}(s-l_0/2)^2\zeta\,ds$. Then $a_0$ is uniformly positive and $a_1=O(\kappa)$, so $P_C>0$
for small fixed $\kappa$. Its two moments coincide with those of $\mathcal P B_C$. It is smooth, $Z$
invariant, compatible with reversal since the centered moment changes sign, and constant near all
endpoints.

To solve $G_{Z,Y}k^C=P_C-B_C$, note that near either endpoint, in signed time from that endpoint,
$B_C=\dot\varphi^2$ is independent of $s$. Take $k_{11}^{(0)}=s^2(\dot\varphi^2-b_*)$ times an even
cutoff equal to one near zero. The coefficient $\dot\varphi^2-b_*$ is independent of the mark
because phase rotation acts on the physical endpoint bundle.
Lemma~\ref{endextension} with $j=2$ therefore applies, and
$-Y^2k_{11}^{(0)}/2=P_C-B_C$ near the endpoint. Put $r=P_C-B_C+\tfrac12Y^2 k_{11}^{(0)}$.
It vanishes near both endpoints. Its $Z$ average has both
moments zero since $k_{11}^{(0)}$ and its first derivative vanish
at the ends, and $P_C$ was chosen to match both moments. On each arc put
\[
k_{11}^{(1)}=-2\int_0^s(s-v)\mathcal P r(v)\,dv .
\]
Here $\mathcal P r(v)$ means evaluation at time $v$ on the same
$Y$ segment. Near the initial endpoint the integral vanishes since
the integrand does. Near the terminal endpoint the integral is
$-2s\int_0^{l_0}\mathcal P r(v)\,dv+
2\int_0^{l_0}v\mathcal P r(v)\,dv=0$ by the two moment conditions.
This gives a smooth function supported away from the ends with
$-\tfrac12Y^2 k_{11}^{(1)}=\mathcal P r$. Solve
$Z^2 k_{22}^C=-2(r-\mathcal P r)$ with zero mean by using
$-2(1+2T)^{-2}\mathcal I^2(r-\mathcal P r)$ at $T=1$. This solution vanishes near the ends as well. The choice
$k_{12}^C=0,\ k_{11}^C=k_{11}^{(0)}+k_{11}^{(1)}$ proves \eqref{eq:7.6}, with value $P_C$. For compatibility, $k_{11}^{(1)}$ is the unique solution
with zero initial value and first derivative, and these data also
vanish at the other endpoint. Thus reversing an arc gives the
solution on the reversed arc by uniqueness. The zero-mean solution
for $k_{22}^C$ is unique on each position circle and $Z^2$ is
unchanged by reversal. Both constructions commute with the shift
and phase identifications. Extend both arrays as in
Section~\ref{sec:7.1} using only the gradient lines near $c=1/4$.
In particular their entries on $\mathcal D$ vanish identically. Keep the array $k^C$ fixed for $T$ near one while $h^C(T)$ uses the
actual $Z$ in the construction.

\clearpage
\section{Choice of parameters and positivity on every two-plane}\label{sec:8}

\subsection{Fixing the parameters}
Fix one admissible $\ell$ throughout. All marked spaces below are
compact and fixed independently of the metric parameters. After choosing $D_0,\lambda,\eta$ and the initial angular
arrays, the remaining choices are made in the order
\[
  \tau\ ,\qquad T\ ,\qquad k^D\ ,\qquad
  (\gamma,D)\ ,\qquad j\ ,\qquad \epsilon .
\]
In particular there is no estimate on the required size of
$\epsilon$ uniform in the other parameters. We first fixed
$D_0,\lambda,\eta$ in
Section~\ref{sec:4}. The arrays $h(T),h^C(T),k^C$ have now been fixed independently of $\tau$. All
are interpreted by the additive convention \eqref{eq:2.2}, with chosen smooth extensions.

At $T=1$ both first arrays satisfy \eqref{eq:3.3}. On
$\mathcal D$ use $(U,V)$ and on $\mathcal C$ use
$(U+V,-U+V)$, also for the local extensions of the bases to the
transverse disks. Let $A^D_\tau(T),A^C_\tau(T)$ be the coefficients
of the squared amplitudes in the respective minimized numerators
at $\epsilon=0$, as in Section~\ref{sec:3.3}. They already include
the loss from the displacement of the minimizing plane and point.
No further determinant factor is needed when using these coefficients.
Choose $0<\tau<1/(a^2+b^2)$ sufficiently small that
\[
\begin{gathered}
  \lambda^2\|4\tau A^D_\tau(1)-\mathcal F(h(1))\|_\infty<\eta,\\
  4\tau A^C_\tau(1)-W^2 h^C_{22}(1)+G_{Z(1),Y}k^C>0 .
 \end{gathered}
\]
These follow from \eqref{eq:3.4} and \eqref{eq:7.6}. At \emph{this fixed} $\tau$, choose a
transcendental $T$ sufficiently close to one so that
\begin{equation}\label{eq:8.1}
\begin{gathered}
      \Xi(K'+4\tau\lambda^2 A^D_\tau(T))>2\eta\quad\text{on }S,\\
      4\tau A^C_\tau(T)-W_D^2h^C_{22}(T)+G_{Z(T),Y}k^C>0
                            \quad\text{for }D\text{ near }D_0 .
\end{gathered}
\end{equation}
To check the first inequality, $K'$ is phase-invariant and
$\Xi$ has operator norm one in the supremum norm. At $T=1$ its
left side differs from $K'+\lambda^2B_0$ by less than $\eta$
by \eqref{eq:5.1}, so it exceeds $3\eta$ on $S$ by \eqref{eq:4.5}.
The identity $G_{Z(T)}h(T)=0$ holds for all nearby $T$. The
minimized coefficient thus varies continuously at fixed $\tau$,
as established in Section~\ref{sec:3.3}. The second left side is
strictly positive at $(T,D)=(1,D_0)$ and is jointly continuous.
Compactness gives one neighborhood on which both requirements
hold. It contains a transcendental $T$. The argument uses the
uniform-in-$\tau$ estimate \eqref{eq:3.4} only at $T=1$.

By \eqref{eq:6.2} choose an array $k^D\in\mathcal B_2^3$ with
\[
K'+4\tau\lambda^2 A^D_\tau(T)+G_{Z(T)}k^D>0
                                   \quad\text{on }S .
\]
Now set $D=D_0+\gamma L$ with $\gamma>0$ sufficiently small. Taylor expansion in $\gamma$,
nonnegativity of $K_{D_0}$, and its strictly positive minimum off any neighborhood of $S$ imply
\begin{equation}\label{eq:8.2}
K_D+\gamma(4\tau\lambda^2 A^D_\tau(T)+G_{Z(T)}k^D)>0
                                   \quad\text{on }\mathcal D .
\end{equation}
For detail, if $F_D=K'+4\tau\lambda^2 A^D_\tau(T)+G_{Z(T)}k^D$,
the left side of \eqref{eq:8.2} is
$K_{D_0}+\gamma F_D+O(\gamma^2)$ uniformly. On a neighborhood
of $S$ we have $F_D\ge c_1>0$, so the sum is at least
$\gamma c_1/2$ for small $\gamma>0$. On the compact complement
$K_{D_0}\ge c_2>0$ if the complement is nonempty, and the sum is at
least $c_2/2$ after shrinking $\gamma$. Require also the second
assertion of \eqref{eq:8.1}. With this $D$ choose the cross term correction $j$ of
\eqref{eq:5.6}. All three distinct arrays are extended by the rule of Section~\ref{sec:4},
preserving the common flats. No choices after $\tau$ require further shrinking it.

\subsection{The metric and its two minima}\label{sec:8.2}
For sufficiently small $\epsilon>0$ let
\begin{equation}\label{eq:8.3}
\begin{aligned}
 E&=TI+\epsilon D,\qquad s_D=2\lambda\sqrt{\tau\gamma}\,\epsilon^{3/2},\\
 g^D&=g_{\tau,E}+s_D\big(h(T)+\epsilon j\big)+\gamma\epsilon^3 k^D,\\
 g&=g^D+2\tau\epsilon^2 h^C(T)+\tau\epsilon^4 k^C .
\end{aligned}
\end{equation}
Each array on the right of \eqref{eq:8.3} denotes its chosen
extension followed by \eqref{eq:2.2} with the current $E$.
Both $E$ and $g$ are positive definite for small $\epsilon$ by
compactness and convergence to $TI$ and $g_{\tau,TI}$, respectively.
All the tensors in this formula have bounded derivatives at fixed
$\tau,T,D$ as $\epsilon\to0$. The curvature numerator, including
its derivatives in the flag variables, is smooth in independent
tensor amplitudes near zero. This follows in coordinates because
curvature uses the metric, its inverse and at most two derivatives.
Thus we may expand in the amplitudes first and then substitute the
powers in \eqref{eq:8.3}.

On either family denote by $c_\bullet,b_\bullet,Q_\bullet$ the
unminimized quadratic coefficient at the center, the transverse
gradient of the linear variation, and the unperturbed transverse
quadratic form, respectively, all for its own first tensor at
$\epsilon=0$ and at the chosen $\tau,T$. Here
$\bullet\in\{D,C\}$. By Section~\ref{sec:3.3},
\[
 A_\tau^\bullet(T)=c_\bullet-\tfrac14
 b_\bullet^t Q_\bullet^{-1}b_\bullet .
\]
For brevity the orders below suppress dependence on all fixed
choices. They are uniform in the marked flag.

\smallskip
\noindent\emph{Distinct kernels.}
On $\mathcal D$ the original central numerator and its normal derivative are given by
\eqref{eq:3.1}. By \eqref{eq:3.2}, \eqref{eq:5.1}, and \eqref{eq:5.6} the linear contribution of
$s_D(h+\epsilon j)$ is $O_\tau(s_D\epsilon^2)=o_\tau(\epsilon^3)$. The other distinct term
contributes $\gamma\epsilon^3 G_Z k^D+o_\tau(\epsilon^3)$. Since the common arrays have identically
zero angular entries on the distinct family for all $E$, their central linear contributions from
\eqref{eq:3.2} are $O_\tau(\epsilon^4)$. The only quadratic contribution through order $\epsilon^3$
comes from $s_Dh$, since the largest other amplitude is
$O(\epsilon^2)$ and $s_D\epsilon^2=O(\epsilon^{7/2})$. More
precisely the central value $N(0)$ and transverse gradient are
\[
 \begin{aligned}
 N(0)&=\epsilon^3(K_D+\gamma G_Zk^D)+s_D^2 c_D
          +o_\tau(\epsilon^3),\\
 d_\perp N(0)&=s_D b_D+O_\tau(\epsilon^2)
             =s_D b_D+o_\tau(s_D).
 \end{aligned}
\]
The second line also uses the transverse estimate for the
background in \eqref{eq:3.1}. Since the transverse quadratic
part tends to $Q_D$, minimization subtracts
$s_D^2 b_D^t Q_D^{-1}b_D/4+o_\tau(\epsilon^3)$. Therefore the
minimum on each transverse disk is
\[
 \epsilon^3\left(K_D+\gamma(4\tau\lambda^2 A^D_\tau(T)
                                      +G_Z k^D)\right)+o_\tau(\epsilon^3).
\]

This is positive by \eqref{eq:8.2}.

\smallskip
\noindent\emph{Common kernel.}
On $\mathcal C$ the metric $g^D$ has the same parallel flats as $g_{\tau,E}$, with zero central
value and zero gradient and positive normal Hessian for small $\epsilon$, by Section~\ref{sec:4}.
Its first variation on these flats is exactly the angular operator for \eqref{eq:7.1}. Using
commutation and both identities \eqref{eq:3.3} for $h^C(T)$ gives
\[
G_{Z+\epsilon W_D,Y}h^C
     =\epsilon W_D(Yh^C_{12}-Zh^C_{22})
          -\tfrac12\epsilon^2 W_D^2 h^C_{22}
     =-\tfrac12\epsilon^2 W_D^2 h^C_{22}.
\]
Expand the final two terms of \eqref{eq:8.3} about the
\emph{whole} metric $g^D$. This is important because $s_D$ is
larger than $\epsilon^2$. The preceding exact flat calculation
already includes its effect on the central linear variation.
Set $s_C=2\tau\epsilon^2$. The quadratic coefficient for $h^C$
at $g^D$ is $c_C+o_\tau(1)$ and its linear transverse gradient
is $b_C+o_\tau(1)$ by smooth convergence. All products involving
the amplitude $\tau\epsilon^4$ and another common amplitude are
$o_\tau(\epsilon^4)$. Hence
\[
 \begin{aligned}
 N(0)&=\tau\epsilon^4(-W_D^2h^C_{22}+G_{Z,Y}k^C)
       +s_C^2c_C+o_\tau(\epsilon^4),\\
 d_\perp N(0)&=s_C b_C+o_\tau(s_C).
 \end{aligned}
\]
There is no background gradient in the second line, by the
criticality proved in Section~\ref{sec:4}. Minimization subtracts
$s_C^2 b_C^t Q_C^{-1} b_C/4+o_\tau(\epsilon^4)$.
The transverse minimum therefore has the following expansion,
whose leading coefficient is positive by \eqref{eq:8.1}.
\[
\tau\epsilon^4\big(4\tau A^C_\tau(T)
                  -W_D^2 h^C_{22}(T)+G_{Z,Y} k^C\big)+o_\tau(\epsilon^4).
\]

\smallskip
\noindent\emph{All flags.}
Both leading coefficients have strictly positive minima on their
compact families, at the now fixed parameters. Take finitely many
local transverse charts around the families with smaller products
of compact pieces and short closed disks whose interiors still
cover them. The charts for the two families can be taken disjoint
from the opposite family. By the uniform positive transverse
Hessian at $\epsilon=0$, after shrinking the disks the numerator
has positive transverse Hessian throughout each disk, and this
persists for small $\epsilon$. The critical point supplied by the
implicit function theorem is interior and the unique minimum
there. The uniform remainder estimates allow a single
$\epsilon_0>0$ such that both minima are positive for every
$0<\epsilon<\epsilon_0$.

On the compact complement of the interiors consider the actual
sectional curvature of $C_E$ applied to the source planes. At
$\epsilon=0$ this function has a positive minimum by
Section~\ref{sec:2}. Uniform convergence preserves at least half
this minimum after further decreasing $\epsilon_0$. As $C_E$ is
invertible at every point, these estimates include every actual
two-plane. The squared area of each pair of columns is positive,
so this proves Theorem~\ref{main}.\hfill$\square$

\medskip
\noindent\textbf{The least sectional curvature.}
For clarity one can also track the area in the preceding argument.
Write $g(\epsilon)$ for \eqref{eq:8.3} and
\[
 L_C=4\tau A_\tau^C(T)-W_D^2h^C_{22}(T)+G_{Z(T),Y}k^C
 \quad\text{on }\mathcal C .
\]
For the fixed parameters of this section,
\[
 \lim_{\epsilon\downarrow0}
 \epsilon^{-4}\min\sec_{g(\epsilon)}
 =\frac{\tau}{4(1+2T)}\min_{\mathcal C} L_C>0 .
\]
Indeed the source columns $U+V,-U+V$ have Gram matrix $2I$ and
moments $2A,0$, with $|A|=1$. By \eqref{eq:2.1} the limiting
Gram matrix of their images at a common flag is therefore
$\operatorname{diag}(2+4T,2)$. Its determinant is $4(1+2T)$.
Choose a center minimizing $L_C$ and take the normal minimizer
of the numerator there. Its transverse coordinates tend to zero.
Dividing by the squared area gives the asserted upper limit bound.

Conversely, for any sequence $\epsilon\downarrow0$ choose source
flags whose images minimize sectional curvature. After passage to
a subsequence their limit is a reference zero flag, by uniform
convergence and the upper bound. It cannot lie in $\mathcal D$,
where the numerator is bounded below by a positive multiple of
$\epsilon^3$ and the squared areas stay bounded above in the local
charts. Thus the limit is in $\mathcal C$. In a chart about this
limit the numerator is at least the minimum over the corresponding
transverse disk, hence at least
$\tau\epsilon^4\min_{\mathcal C}L_C+o_\tau(\epsilon^4)$ uniformly.
The denominator tends to $4(1+2T)$. Applying this argument to a
subsequence realizing the lower limit proves the formula.



\phantomsection

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Chongqing University of Technology}\par
\smallskip
\begin{tabular}{@{}ll@{}}
Kefeng Liu & \href{mailto:kefengliu@cqut.edu.cn}{\texttt{kefengliu@cqut.edu.cn}}\\[2pt]
Hao Xu & \href{mailto:haoxu@cqut.edu.cn}{\texttt{haoxu@cqut.edu.cn}}
\end{tabular}
\end{minipage}

\addcontentsline{toc}{section}{\refname}
\begin{thebibliography}{99}
\small\raggedright
\bibitem{GJQT}
J.~Ge, Z.~Jiang, C.~Qian and W.~Tuschmann,
\emph{A counterexample to the Klingenberg--Sakai conjecture},
\href{https://arxiv.org/abs/2612.28939}{arXiv:2612.28939} (2026).
\bibitem{KPT}
V.~Kapovitch, A.~Petrunin and W.~Tuschmann,
\emph{Non-negative pinching, moduli spaces and bundles with infinitely many souls},
\href{https://doi.org/10.4310/jdg/1143571988}{J.~Differential Geom. \textbf{71} (2005), 365--383}.
\href{https://arxiv.org/abs/math/0411179}{arXiv:math/0411179}.
\bibitem{LiPetersen}
X.~Li and P.~Petersen,
\emph{Deforming the product metric on $\mathbb{CP}^2\times\mathbb{CP}^2$
into positive sectional curvature},
\href{https://github.com/xil0005/Preprints/blob/803671ae9e492c433b5ad96e6719ed3282254ea8/deforming-cp2xcp2-positive-sectional-curvature.pdf}{preprint, 22 December 2026}.
\bibitem{LiuXu}
K.~Liu and H.~Xu,
\emph{Positive sectional curvature on $\mathbb{CP}^2\times\mathbb{CP}^2$},
Zenodo, 19 December 2026,
\href{https://doi.org/10.5281/zenodo.25410480}{doi:10.5281/zenodo.25410480}.
\bibitem{ONeill}
B.~O'Neill, \emph{The fundamental equations of a submersion},
Michigan Math.~J. \textbf{13} (1966), 459--469.
\bibitem{Ottenburger}
S.~S.~Ottenburger, \emph{Geometric deformations and topology in positive sectional curvature},
\href{https://arxiv.org/abs/2612.13073}{arXiv:2612.13073} (2026).
\bibitem{Serre}
J.-P.~Serre, \emph{Groupes d'homotopie et classes de groupes ab\'eliens},
Ann. of Math. (2) \textbf{58} (1953), 258--294.
\bibitem{Yau}
S.-T.~Yau, \emph{Open problems in geometry},
in \emph{Differential Geometry. Partial Differential Equations on Manifolds},
Proc. Sympos. Pure Math. \textbf{54}, Part 1, Amer. Math. Soc.,
Providence, RI, 1993, 1--28.
\href{https://doi.org/10.1090/pspum/054.1/1216573}{doi:10.1090/pspum/054.1/1216573}.
\bibitem{KS86}
W.~Klingenberg and T.~Sakai,
\emph{Remarks on the injectivity radius estimate for almost $1/4$-pinched manifolds},
in \emph{Curvature and Topology of Riemannian Manifolds} (Katata, 1985),
Lecture Notes in Math. \textbf{1201}, Springer, Berlin, 1986, 156--164.
\href{https://doi.org/10.1007/BFb0075653}{doi:10.1007/BFb0075653}.
\bibitem{ACH}
M.~Alattar, D.~Corro and J.~Harvey,
\emph{The Klingenberg--Sakai conjecture and uniform positive pinching on $S^2\times S^3$},
\href{https://arxiv.org/abs/2612.27612}{arXiv:2612.27612} (2026).
\bibitem{ShenSu}
W.~Shen and Y.~Su,
\emph{Linear circle quotients of products of odd-dimensional spheres:
classification and geometric applications},
\href{https://arxiv.org/abs/2611.14144v1}{arXiv:2611.14144v1} (2026).
\end{thebibliography}
\end{document}